\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{mathtools}
\usepackage{amsmath, amsthm, amssymb, amsfonts}
\usepackage{xcolor}
\usepackage{hyperref}
\hypersetup{colorlinks=true, linkcolor=blue!60!black, citecolor=blue!60!black, urlcolor=blue!60!black}

\usepackage[margin=3cm]{geometry}

\usepackage{caption}

\usepackage{palatino}
\usepackage{enumitem}

\usepackage{mathpazo}

\usepackage[capitalise]{cleveref}
\usepackage{aliascnt}

\usepackage{setspace}

\newtheorem{thm}{Theorem}[section]
\crefname{thm}{Theorem}{Theorems}
\newcommand\newsharedthm[3]{%
  \newaliascnt{#1}{thm}\newtheorem{#1}[#1]{#2}\aliascntresetthe{#1}%
  \crefname{#1}{#2}{#3}}
\newsharedthm{prop}{Proposition}{Propositions}
\newsharedthm{lem}{Lemma}{Lemmas}
\newsharedthm{cor}{Corollary}{Corollaries}
\newsharedthm{conj}{Conjecture}{Conjectures}
\newsharedthm{prob}{Problem}{Problems}
\newsharedthm{ques}{Question}{Questions}
\theoremstyle{definition}
\newsharedthm{defn}{Definition}{Definitions}
\newsharedthm{exam}{Example}{Examples}
\newsharedthm{rmk}{Remark}{Remarks}
\newsharedthm{obsv}{Observation}{Observations}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\fS}{\mathfrak{S}}

\usepackage{booktabs}
\newcommand{\Ep}{\cE_n^{+}}
\newcommand{\Eplus}[1]{\cE_{#1}^{+}}
\newcommand{\ip}[2]{\langle #1, #2\rangle}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\slot}[1]{\,{\scriptstyle\boxed{\scriptstyle #1}}\,}
\DeclareMathOperator{\res}{res}
\title[Nonnegativity in the Fomin--Kirillov algebra]{A counterexample to the Fomin--Kirillov nonnegativity conjecture}
\author[B.-H. Hwang]{Byung-Hak Hwang}
\address{Center for AI and Natural Sciences, Korea Institute for Advanced Study (KIAS), Korea}
\email{byunghakhwang@gmail.com}
\date{December 30, 2026}

\begin{document}

\begin{abstract}
  Fomin and Kirillov conjectured that every Schubert polynomial $\fS_w$, evaluated at the Dunkl elements $\theta_1,\dots,\theta_n$ of the Fomin--Kirillov algebra $\cE_n$, is a nonnegative integer combination of monomials in the generators $[ij]$ with $i<j$. We show that this fails, even with nonnegative rational coefficients, for $n=8$ and $w=16723458$, whose Schubert polynomial is $s_{(4,4)}(x_1,x_2,x_3)$. We find a linear inequality that every monomial of degree eight satisfies and that $\fS_w(\theta)$ violates. We also show that the image of $\fS_w(\theta)$ in the Nichols--Woronowicz algebra $\mathcal B_8$ is not a nonnegative rational combination of images of monomials.
\end{abstract}


\maketitle

\section{Introduction}\label{sec:intro}

Fomin and Kirillov~\cite{FK99} introduced a quadratic algebra $\cE_n$ that models the Schubert calculus of the flag variety of $\mathbb C^n$. It has generators $[ij]$ for distinct $i,j\in[n]$, subject to $[ji]=-[ij]$ and the relations
\begin{equation}\label{eq:relations}
  [ij]^2=0,\qquad
  [ij][kl]=[kl][ij],\qquad
  [ij][jk]+[jk][ki]+[ki][ij]=0,
\end{equation}
where $i,j,k,l$ are distinct in the second relation and $i,j,k$ are distinct in the third. For $i\in[n]$, the \emph{Dunkl element} $\theta_i$ is
\[
  \theta_i=\sum_{j\ne i}[ij].
\]
The Dunkl elements commute, and they generate a subalgebra of $\cE_n$ isomorphic to the cohomology ring of the flag variety, in which the Schubert class of $w\in S_n$ corresponds to $\fS_w(\theta)=\fS_w(\theta_1,\dots,\theta_n)$, where $\fS_w$ is the Schubert polynomial of Lascoux and Sch\"utzenberger~\cite{LS82}. A product $[i_1j_1]\cdots[i_dj_d]$ with $i_1<j_1,\dots,i_d<j_d$ is called a \emph{monomial}.

\begin{conj}[{\cite[Conjecture~8.1]{FK99}}]\label{conj:FK}
  For every $w\in S_n$, the element $\fS_w(\theta)$ of $\cE_n$ is a nonnegative integer linear combination of monomials.
\end{conj}

Fomin and Kirillov showed that \cref{conj:FK} implies the nonnegativity of the structure constants of Schubert polynomials, and that an explicit nonnegative expansion of $\fS_w(\theta)$ would give a combinatorial rule for them~\cite[Remark~8.4]{FK99}. The conjecture also appears in~\cite{Fom99, MPP14, Lee18, FGX26} and in~\cite[Project~A.21(1)]{Kir16}. Lee~\cite[Theorem~1.1]{Lee18} deduced from it the type A case of the Schubert positivity of Chern--Schwartz--Mac\-Pherson classes of Schubert cells. This positivity had been conjectured by Aluffi and Mihalcea~\cite{AM16} and was proved by Aluffi, Mihalcea, Sch\"urmann and Su~\cite{AMSS23}. Fan, Guo and Xiong~\cite[Conjecture~9.1]{FGX26} conjectured that the product of such a class with a Schubert class expands with nonnegative coefficients in the basis of these classes. Their conjecture is equivalent to a conjecture of Kumar~\cite[Conjecture~B]{Kum24}, in type A it follows from \cref{conj:FK}~\cite[Section~9]{FGX26}, and they report that their conjecture holds for $n\le8$.

In~\cite{Pos99}, Postnikov proved the Pieri formulas in $\cE_n$ conjectured by Fomin and Kirillov, and these formulas prove \cref{conj:FK} for the elementary and complete homogeneous symmetric polynomials in $\theta_1,\dots,\theta_k$. M\'esz\'aros, Panova and Postnikov~\cite[Theorem~2]{MPP14} proved it for $s_\lambda(\theta_1,\dots,\theta_k)$ when $\lambda$ is a hook or a hook together with the box in position $(2,2)$. The polynomials $s_\lambda(x_1,\dots,x_k)$ are Schubert polynomials of Grassmannian permutations, so these results are cases of \cref{conj:FK}.

We show that \cref{conj:FK} is false. Write $\Ep$ for the set of nonnegative rational linear combinations of monomials in $\cE_n$. (Fomin and Kirillov use $\cE_n^{+}$ for the smaller set of nonnegative integer combinations.)

\begin{thm}\label{thm:main}
  Let $n=8$ and $w=16723458$. Then
  \[
    \fS_w(\theta)=s_{(4,4)}(\theta_1,\theta_2,\theta_3)
  \]
  does not belong to $\Eplus{8}$. In particular, \cref{conj:FK} fails for this $w$.
\end{thm}

Independently of this work, Lee~\cite{Lee26} proved that $s_{(4,4)}(\theta_1,\theta_2,\theta_3)\notin\Eplus{8}$ by a computer-assisted construction of a linear functional. We prove \cref{thm:main} in \cref{sec:proof-main}. In \cref{sec:implications}, we show that several conjectures related to \cref{conj:FK} fail as well.

The counterexample belongs to an infinite family. For $a\ge b\ge1$ and $2\le k<n$ with $a\le n-k$, the element $s_{(a,b)}(\theta_1,\dots,\theta_k)$ equals $\fS_w(\theta)$ for the Grassmannian permutation $w\in S_n$ with descent at $k$ and shape $(a,b)$. M\'esz\'aros, Panova and Postnikov~\cite[Section~6]{MPP14} proposed partitions with two parts, through the Jacobi--Trudi identity, as the next case to study. Their partitions have first part $n-k$, and for these the element lies in $\Ep$ by \cref{rmk:small}. Yu~\cite[Theorem~1.1]{Yu26} found, by other means, a positive rule for the Schubert expansion of the product of a Schubert polynomial with $s_{(a,b)}(x_1,\dots,x_k)$.

\begin{thm}\label{thm:family}
  Let $a\ge b\ge4$, $k\ge3$ and $n\ge a+b+k-3$. Then $s_{(a,b)}(\theta_1,\dots,\theta_k)\notin\Ep$.
\end{thm}

Taking $a=b=4$ and $k=3$ in \cref{thm:family} shows that \cref{conj:FK} fails for every $n\ge8$. The bound on $n$ is sharp for $b=4$.

\begin{cor}\label{cor:sharp}
  Let $a\ge4$ and $3\le k<n$. Then $s_{(a,4)}(\theta_1,\dots,\theta_k)\in\Ep$ if and only if $n\le a+k$.
\end{cor}

We prove \cref{thm:family} and \cref{cor:sharp} in \cref{sec:family}. By \cref{rmk:small}, the hypothesis $k\ge3$ is necessary, and for $n\le a+k$, every $s_{(a,b)}(\theta_1,\dots,\theta_k)$ lies in $\Ep$. An involution of $\cE_n$ defined by Fomin and Kirillov turns \cref{thm:family} and \cref{cor:sharp} into statements about conjugate partitions, given in \cref{cor:conjugate}. For example, $\fS_{14567238}(\theta)=s_{(2,2,2,2)}(\theta_1,\dots,\theta_5)$ does not lie in $\Eplus{8}$ either.

In \cref{app:three}, we show that \cref{conj:FK} holds for every Grassmannian permutation in $S_n$ with $n\le7$. Thus $n=8$ is the smallest $n$ for which \cref{conj:FK} fails for a Grassmannian permutation in $S_n$. We do not know whether \cref{conj:FK} holds for all $w\in S_n$ with $n\le7$.

We now briefly describe the strategy of the proofs. The algebra $\cE_n$ acts on the vector space $\QQ[S_n]$ with basis $S_n$. A generator $[ij]$ with $i<j$ exchanges the entries in positions $i$ and $j$ of a permutation if they are in increasing order, and kills it otherwise. This is essentially the extended Bruhat action in~\cite{Lee18}. A monomial maps each permutation to a permutation or to zero, so its matrix in the basis $S_n$ has all entries in $\{0,1\}$. For $n=8$, we choose five permutations $u_0,\dots,u_4$ and a permutation $g$, and for $z\in\cE_8$, we let $\varphi_i(z)$ be the coefficient of $u_ig$ in $u_i\cdot z$. In \cref{sec:inequality}, we show that every monomial $m$ of degree eight satisfies $\varphi_0(m)\le\varphi_1(m)+\dots+\varphi_4(m)$. The permutations $u_1,\dots,u_4$ are obtained from $u_0$ by relabeling values. A monomial that maps $u_0$ to $u_0g$ but no other $u_i$ to $u_ig$ would give a factorization of a fixed permutation into eight transpositions that contains three prescribed transpositions and at least one of five others. No such factorization exists. On the other hand, in \cref{sec:proof-main}, Postnikov's Pieri formula gives $(\varphi_0,\dots,\varphi_4)=(1,0,0,0,0)$ on $s_{(4,4)}(\theta_1,\theta_2,\theta_3)$. By a computer calculation, all entries of the matrix of this element in the basis $S_8$ are nonnegative, so no entry by itself shows that this element lies outside $\Eplus{8}$.

In \cref{sec:family}, we prove \cref{thm:family}. We reduce to $k=3$ and $n=a+b$, and we then pass from $\cE_{a+b}$ to $\cE_8$ by maps that delete an index occurring in exactly one letter of a monomial. These maps preserve nonnegative combinations of monomials. Composing them with $\psi=\varphi_1+\varphi_2+\varphi_3+\varphi_4-\varphi_0$ gives a linear form that is nonnegative on monomials of degree $a+b$. Its values on products of complete homogeneous symmetric polynomials in $\theta_1,\theta_2,\theta_3$ are sums of coefficients of products of complete homogeneous symmetric polynomials in commuting variables, and we choose these maps so that this linear form takes the value $-1$ on $s_{(a,b)}(\theta_1,\theta_2,\theta_3)$.

The Nichols--Woronowicz algebra $\mathcal B_n$ of~\cite{MS00,Baz06} is a quotient of $\cE_n$. In \cref{sec:nichols}, we show that the action of $\cE_n$ on $\QQ[S_n]$ factors through $\mathcal B_n$ and that the maps of \cref{sec:family} descend to these quotients. We deduce \cref{thm:nichols}, which says that \cref{thm:main,thm:family} and \cref{cor:sharp,cor:conjugate} hold in $\mathcal B_n$ as well.

Every theorem, proposition, lemma and corollary in Sections~\labelcref{sec:intro,sec:algebra,sec:inequality,sec:proof-main,sec:family,sec:nichols} and \cref{app:three} has been formalized in Lean~4. The formalization and the code for the computer calculations in this paper are available at \url{https://github.com/ByungHakHwang/fomin-kirillov-counterexample}.

The remainder of the paper is organized as follows. \Cref{sec:algebra} fixes conventions, recalls the Pieri formula and describes the action on permutations. \Cref{sec:inequality} proves \cref{prop:inequality}, the inequality for monomials of degree eight, and \cref{sec:proof-main} computes the values of $\varphi_0,\dots,\varphi_4$ on $s_{(4,4)}(\theta_1,\theta_2,\theta_3)$ in \cref{prop:coefficients} and proves \cref{thm:main}. \Cref{sec:family} introduces the deletion maps of \cref{lem:deletion}, counts, in \cref{lem:count}, the lifts of a pair of monomials that survive these maps, and proves \cref{thm:family}, \cref{cor:sharp} and \cref{cor:conjugate}. A reader interested only in \cref{thm:main} can skip it. \Cref{sec:nichols} proves that the action on permutations factors through $\mathcal B_n$ and deduces \cref{thm:nichols}. \Cref{sec:implications} derives the consequences for related conjectures. In \cref{app:three}, we prove that $s_{(a,b)}(\theta_1,\dots,\theta_k)$ is a nonnegative integer linear combination of monomials for $b\le3$ and deduce \cref{cor:small} on Grassmannian permutations.

\section{The Fomin--Kirillov algebra}\label{sec:algebra}

This section fixes conventions, recalls the Pieri formula of Postnikov, and describes an action of $\cE_n$ on the vector space spanned by permutations.

\subsection{Conventions}\label{sec:conventions}

We write permutations of $[n]$ in one-line notation $u=u(1)\cdots u(n)$ and compose them as functions, $(uv)(i)=u(v(i))$. For distinct $i,j$, let $t_{ij}=t_{ji}$ be the transposition exchanging $i$ and $j$. Thus $ut_{ij}$ is $u$ with the entries in positions $i$ and $j$ exchanged, and $t_{ij}u$ is $u$ with the values $i$ and $j$ exchanged. For $1\le i<n$, let $s_i=t_{i,i+1}$ be the $i$th simple transposition.

We work over $\QQ$ so that $\Ep$ can contain nonnegative rational combinations of monomials, while Fomin and Kirillov define $\cE_n$ over $\ZZ$. For $i<j<k$, the third relation in~\eqref{eq:relations} reads
\begin{equation}\label{eq:triangle}
  [ij][jk]=[jk][ik]+[ik][ij],\qquad
  [jk][ij]=[ik][jk]+[ij][ik],
\end{equation}
and the other orderings of $\{i,j,k\}$ give the same two relations. Hence $\cE_n$ is the quotient of the free associative algebra on the symbols $[ij]$ with $i<j$ by the ideal generated by the squares $[ij]^2$, the commutators $[ij][kl]-[kl][ij]$ with $\{i,j\}\cap\{k,l\}=\varnothing$, and the relations~\eqref{eq:triangle}. We also call a word $m=[i_1j_1]\cdots[i_dj_d]$ in these symbols a monomial, and we call $d$ its \emph{degree}. Put
\[
  \pi(m)=t_{i_1j_1}t_{i_2j_2}\cdots t_{i_dj_d}\in S_n.
\]
All terms of each defining relation have the same degree and the same permutation $\pi$. Hence $\cE_n$ is graded by degree and by $S_n$. In particular, a homogeneous element of degree $d$ that lies in $\Ep$ is a nonnegative rational combination of monomials of degree $d$. Since a product of monomials is a monomial, $\Ep$ is closed under multiplication.

Since the Dunkl elements commute~\cite[Corollary~5.2]{FK99}, $f(\theta)=f(\theta_1,\dots,\theta_n)$ is well defined for every $f\in\QQ[x_1,\dots,x_n]$. For $1\le i<n$ and $f\in\QQ[x_1,\dots,x_n]$, let $\partial_if$ be the divided difference
\[
  \partial_if=\frac{f(\dots,x_i,x_{i+1},\dots)-f(\dots,x_{i+1},x_i,\dots)}{x_i-x_{i+1}}.
\]
Let $w_0=n\cdots21$ be the longest permutation in $S_n$. The Schubert polynomials $\fS_w$ are determined by
\[
  \fS_{w_0}=x_1^{n-1}x_2^{n-2}\cdots x_{n-1}
\]
and, for $w\in S_n$ and $1\le i<n$ with $w(i)>w(i+1)$, by
\[
  \fS_{ws_i}=\partial_i\fS_w.
\]
A permutation $w$ is \emph{Grassmannian with descent at $k$} if $k$ is its only descent, that is, for $1\le i<n$, we have $w(i)>w(i+1)$ if and only if $i=k$. Its \emph{shape} is the partition
\[
  \lambda(w)=(w(k)-k,\dots,w(2)-2,\,w(1)-1),
\]
with zero parts omitted. It has at most $k$ parts, each at most $n-k$, so it fits in the $k\times(n-k)$ rectangle, and every nonempty partition that fits in this rectangle is the shape of exactly one Grassmannian permutation with descent at $k$. By~\cite[(4.8)]{Mac91},
\[
  \fS_w=s_{\lambda(w)}(x_1,\dots,x_k),
\]
where $s_\lambda$ is the Schur function.
For $a\ge b\ge1$, the Jacobi--Trudi identity gives
\begin{equation}\label{eq:JT}
  s_{(a,b)}=h_ah_b-h_{a+1}h_{b-1}
\end{equation}
in any number of variables, where $h_r$ is the complete homogeneous symmetric polynomial of degree $r$ and $h_r=0$ for $r<0$.

\subsection{The Pieri formula}\label{sec:pieri}

For $I\subseteq[n]$ and $r\ge0$, we write $e_r(\theta_I)$ and $h_r(\theta_I)$ for the elementary and complete homogeneous symmetric polynomials of degree $r$ in the Dunkl elements $\theta_i$ with $i\in I$. We write $s_\lambda(\theta_I)$ similarly for Schur polynomials. For example, $h_r(\theta_{[3]})=h_r(\theta_1,\theta_2,\theta_3)$.

\begin{thm}[{\cite[Theorem~3.1]{Pos99}}]\label{thm:pieri}
  Let $I\subseteq[n]$, $J=[n]\setminus I$ and $r\ge0$. Then
  \[
    e_r(\theta_I)=\sum[i_1j_1][i_2j_2]\cdots[i_rj_r],
  \]
  where the sum runs over all sequences of distinct $i_1,\dots,i_r\in I$ and all sequences $j_1\le\cdots\le j_r$ in $J$.
\end{thm}

Postnikov states this formula in a quantum deformation of $\cE_n$, and \cref{thm:pieri} is its classical case. For $1\le k<n$, we call the indices $1,\dots,k$ \emph{low} and the indices $k+1,\dots,n$ \emph{high}. For $r\ge0$, let $\cH_{k,n}(r)$ be the set of words $[i_1c_1][i_2c_2]\cdots[i_rc_r]$ in which $i_1\le\cdots\le i_r$ are low and $c_1,\dots,c_r$ are distinct high indices. Each word in $\cH_{k,n}(r)$ is a concatenation of blocks $[ic_1][ic_2]\cdots[ic_f]$, one for each low index $i$ in increasing order, and no high index occurs twice.

\begin{cor}\label{cor:pieri}
  For $1\le k<n$ and $r\ge0$,
  \[
    h_r(\theta_1,\dots,\theta_k)=\sum_{m\in\cH_{k,n}(r)}m.
  \]
  In particular, $h_r(\theta_1,\dots,\theta_k)\in\Ep$, and $h_r(\theta_1,\dots,\theta_k)=0$ for $r>n-k$.
\end{cor}

This was conjectured in~\cite[Conjecture~11.1]{FK99} and proved in~\cite{Pos99}. We include a short derivation from \cref{thm:pieri}.

\begin{proof}
  By \cref{thm:pieri} with $I=[n]$, we have $e_r(\theta_1,\dots,\theta_n)=0$ for $r\ge1$, so $\prod_{i=1}^n(1+t\theta_i)=1$ in $\cE_n[[t]]$, where $t$ is a formal variable that commutes with $\cE_n$. Hence $\prod_{i=1}^k(1+t\theta_i)^{-1}=\prod_{j=k+1}^n(1+t\theta_j)$, and for every $r\ge0$, comparing the coefficients of $t^r$ gives
  \[
    h_r(\theta_1,\dots,\theta_k)=(-1)^re_r(\theta_{k+1},\dots,\theta_n).
  \]
  By \cref{thm:pieri} with $I=\{k+1,\dots,n\}$, the right-hand side is the sum of $(-1)^r[c_1i_1]\cdots[c_ri_r]$ over distinct high indices $c_1,\dots,c_r$ and low indices $i_1\le\cdots\le i_r$. Since $(-1)^r[c_1i_1]\cdots[c_ri_r]=[i_1c_1]\cdots[i_rc_r]$, this is the stated sum. A monomial in $\cH_{k,n}(r)$ needs $r$ distinct high indices, so the sum is empty for $r>n-k$.
\end{proof}

\subsection{An action on permutations}\label{sec:representation}

Let $\QQ[S_n]$ be the $\QQ$-vector space with basis $S_n$. For $i<j$ and $u\in S_n$, put
\begin{equation}\label{eq:action}
  u\cdot[ij]=
  \begin{cases}
    ut_{ij} & \text{if } u(i)<u(j),\\
    0 & \text{otherwise,}
  \end{cases}
\end{equation}
and let $[ji]$ act as $-[ij]$. We write this action on the right. Words act letter by letter from left to right, so that $u\cdot(mm')=(u\cdot m)\cdot m'$. Up to the relabeling $u\mapsto w_0u$, which complements values, the action~\eqref{eq:action} is the extended Bruhat action of Lee~\cite[Equation~(2)]{Lee18}. The Bruhat representation of Fomin and Kirillov~\cite[Equation~(3.1)]{FK99} uses the same rule, except that $[ij]$ acts only when the exchange increases the number of inversions by one. In our action, $[ij]$ acts whenever the exchange increases the number of inversions. The proof of the following lemma is straightforward, and we omit it.

\begin{lem}\label{lem:module}
  The operators~\eqref{eq:action} satisfy the defining relations of $\cE_n$. Hence $\QQ[S_n]$ is a right $\cE_n$-module. For every monomial $m$ and every $u\in S_n$, $u\cdot m$ is $u\pi(m)$ or $0$.
\end{lem}

Let $\ip{\cdot}{\cdot}$ be the bilinear form on $\QQ[S_n]$ for which $S_n$ is an orthonormal basis. Thus, for $u,v\in S_n$ and $z\in\cE_n$, $\ip{u\cdot z}{v}$ is the coefficient of $v$ in $u\cdot z$.

We now describe the action of complete homogeneous symmetric polynomials in $\theta_1,\dots,\theta_k$.

\begin{lem}\label{lem:move}
  Let $1\le k<n$, $r\ge0$ and $u,v\in S_n$. Then $\ip{u\cdot h_r(\theta_1,\dots,\theta_k)}{v}$ is $0$ or $1$. It equals $1$ if and only if the following hold.
  \begin{enumerate}[label=(\roman*)]
    \item $v(c)\le u(c)$ for every high index $c$, and $v(c)<u(c)$ for exactly $r$ of them.
    \item Every cycle of $v^{-1}u$ of length at least two contains exactly one low index.
  \end{enumerate}
  In this case, exactly one monomial $m\in\cH_{k,n}(r)$ satisfies $u\cdot m=v$. It is the product over $i=1,\dots,k$, in increasing order, of $[ic_1]\cdots[ic_f]$, where $(i\,c_1\,\dots\,c_f)$ is the cycle of $v^{-1}u$ containing $i$.
\end{lem}

For example, let $k=3$, $u=15276834$ and $v=15763824$. Then $v(c)<u(c)$ for the high indices $c=4,5,7$, $v(c)=u(c)$ for $c=6,8$, and $v^{-1}u=(3\,7\,5\,4)$. Hence $\ip{u\cdot h_3(\theta_1,\theta_2,\theta_3)}{v}=1$, and the monomial is $[37][35][34]$.

Suppose that~(i) holds, and let $v^{-1}u$ map an index $j$ to a high index $c\ne j$. Then $v(c)=u(j)\ne u(c)$, so $u(j)<u(c)$ by~(i). Hence, following a cycle of $v^{-1}u$ backwards from a high index, the values of $u$ decrease as long as the indices are high. So every cycle of length at least two contains a low index, and~(ii) says that no cycle contains two low indices. If~(ii) also holds, let $(i\,c_1\,\dots\,c_f)$ be the cycle of $v^{-1}u$ containing a low index $i$. Then $c_1,\dots,c_f$ are high, and $u(i)<u(c_1)<\dots<u(c_f)=v(i)$ if $f\ge1$, while $v(i)=u(i)$ if $f=0$.

\begin{proof}[Proof of \cref{lem:move}]
  By \cref{cor:pieri,lem:module}, $\ip{u\cdot h_r(\theta_1,\dots,\theta_k)}{v}$ is the number of $m\in\cH_{k,n}(r)$ with $u\cdot m=v$. We first compute $u\cdot m$ for $m\in\cH_{k,n}(r)$. Consider the block $[ic_1]\cdots[ic_f]$ of a low index $i$ in $m$, and put $c_0=i$. The other blocks involve other low and high indices. Hence, just before this block, the positions $i,c_1,\dots,c_f$ still hold their values under $u$, and the later blocks do not change these positions.
 For $1\le j\le f$, position $i$ holds $u(c_{j-1})$ just before the letter $[ic_j]$, and position $c_j$ holds $u(c_j)$. Hence the block does not kill the permutation it acts on if and only if $u(i)<u(c_1)<\cdots<u(c_f)$, and then it puts $u(c_f)$ in position $i$ and $u(c_{j-1})$ in position $c_j$ for $1\le j\le f$.

  Now let $m\in\cH_{k,n}(r)$ with $u\cdot m=v$. By the computation above, for the block $[ic_1]\cdots[ic_f]$ of each low index $i$, the permutation $v^{-1}u$ maps $c_{j-1}$ to $c_j$ for $1\le j\le f$ and $c_f$ to $i$, and it fixes the high indices that do not occur in $m$. Thus $(i\,c_1\,\dots\,c_f)$ is the cycle of $v^{-1}u$ containing $i$, and every cycle of length at least two is of this form with $f\ge1$. This gives~(ii) and shows that $m$ is the monomial described in the statement. Moreover, $v(c_j)=u(c_{j-1})<u(c_j)$ for the $r$ high indices $c_j$ of $m$, and $v(c)=u(c)$ for the other high indices $c$, which gives~(i).

  Conversely, suppose that (i) and (ii) hold, and let $m$ be the monomial described in the statement. By~(ii), different low indices lie in different cycles of $v^{-1}u$, the other indices in these cycles are high, and together these cycles contain every high index that $v^{-1}u$ does not fix, that is, every high index $c$ with $v(c)\ne u(c)$. By~(i), there are exactly $r$ such indices, so $m$ has exactly $r$ letters, with distinct high indices, and $m\in\cH_{k,n}(r)$. As shown after the statement, $u(i)<u(c_1)<\cdots<u(c_f)$ along the cycle of each low index $i$. Thus the computation above shows that $u\cdot m$ holds $u(c_{j-1})=v(c_j)$ in position $c_j$ and $u(c_f)=v(i)$ in position $i$ for each low index $i$, and agrees with $u$ and $v$ in the positions of the remaining high indices. Hence $u\cdot m=v$.
\end{proof}

\section{An inequality for monomials of degree eight}\label{sec:inequality}

In this section, $n=8$. We prove a linear inequality among five linear forms of the type $z\mapsto\ip{u\cdot z}{v}$, valid on every monomial of degree eight. Let
\[
  g=65423817,
\]
and let $u_0,\dots,u_4$ be the permutations in \cref{tab:starts}. Put $\sigma_i=u_iu_0^{-1}$, so that $u_i=\sigma_iu_0$. For $0\le i\le4$ and $z\in\cE_8$, put
\[
  \varphi_i(z)=\ip{u_i\cdot z}{u_ig}.
\]
Each $\varphi_i$ is a linear form on $\cE_8$ by \cref{lem:module}, and $\varphi_i(m)\in\{0,1\}$ for every monomial $m$.

\begin{table}[ht]
  \centering
  \begin{tabular}{cccl}
    \toprule
    $i$ & $u_i$ & $u_ig$ & $\sigma_i=u_iu_0^{-1}$ \\
    \midrule
    $0$ & $15276834$ & $86752413$ & identity \\
    $1$ & $15286734$ & $76852413$ & $t_{78}$ \\
    $2$ & $25176834$ & $86751423$ & $t_{12}$ \\
    $3$ & $15267834$ & $87652413$ & $t_{67}$ \\
    $4$ & $12374856$ & $84723615$ & $13562478$ \\
    \bottomrule
  \end{tabular}
  \caption{The five permutations $u_i$, the permutations $u_ig$ for $g=65423817$, and the permutations $\sigma_i$ with $u_i=\sigma_iu_0$.}
  \label{tab:starts}
\end{table}

\begin{lem}\label{lem:coupling}
  Let $m=[i_1j_1]\cdots[i_dj_d]$ be a monomial and $u\in S_n$ with $u\cdot m\ne0$. Let $u^{(0)}=u$ and $u^{(s)}=u^{(s-1)}\cdot[i_sj_s]$ for $1\le s\le d$, and let $\alpha_s=u^{(s-1)}(i_s)$ and $\beta_s=u^{(s-1)}(j_s)$. Then $\alpha_s<\beta_s$ and $u^{(s)}=t_{\alpha_s\beta_s}u^{(s-1)}$ for every $s$, so that $u\cdot m=t_{\alpha_d\beta_d}\cdots t_{\alpha_1\beta_1}u$. Moreover, for $\sigma\in S_n$,
  \[
    (\sigma u)\cdot m=
    \begin{cases}
      \sigma(u\cdot m) & \text{if } \sigma(\alpha_s)<\sigma(\beta_s) \text{ for all } s,\\
      0 & \text{otherwise.}
    \end{cases}
  \]
\end{lem}

\begin{proof}
  The first assertions follow immediately from~\eqref{eq:action}. For the last assertion, suppose that $\sigma(\alpha_{s'})<\sigma(\beta_{s'})$ for all $s'<s$. By induction, the image of $\sigma u$ under the first $s-1$ letters is $\sigma u^{(s-1)}$, whose entries in positions $i_s$ and $j_s$ are $\sigma(\alpha_s)$ and $\sigma(\beta_s)$. If $\sigma(\alpha_s)<\sigma(\beta_s)$, then the next letter gives $\sigma u^{(s-1)}t_{i_sj_s}=\sigma u^{(s)}$. Otherwise it gives zero.
\end{proof}

We use two standard facts about products of transpositions.

\begin{lem}\label{lem:transpositions}
  Let $\tau_1,\dots,\tau_d$ be transpositions in $S_n$.
  \begin{enumerate}[label=(\alph*)]
    \item Choose $e$ of the factors of $\tau_d\cdots\tau_1$, and let $\rho$ be their product in the same order. Then $\tau_d\cdots\tau_1=\rho\rho'$, where $\rho'$ is a product of $d-e$ transpositions, and the factors of $\rho$ and $\rho'$ together generate the same subgroup as $\tau_1,\dots,\tau_d$.
    \item For $\sigma\in S_n$, let $\operatorname{cyc}(\sigma)$ be its number of cycles, including fixed points. Then $d\ge n-\operatorname{cyc}(\tau_d\cdots\tau_1)$, and if equality holds, each factor exchanges two numbers in one cycle of $\tau_d\cdots\tau_1$.
  \end{enumerate}
\end{lem}

\begin{proof}
  For (a), let $\tau$ be a chosen factor and $\tau'$ an unchosen factor just to its left. Then $\tau'\tau=\tau(\tau\tau'\tau)$, and $\tau\tau'\tau$ is a transposition. Moving the chosen factors to the left one step at a time in this way gives the factorization. Each step replaces $\tau'$ by $\tau\tau'\tau$, which does not change the subgroup generated together with $\tau$.

  For (b), multiplying a permutation on the left by a transposition changes its number of cycles by one, and it decreases the number if and only if the two exchanged numbers lie in different cycles, which are then merged. The identity has $n$ cycles, so $d\ge n-\operatorname{cyc}(\tau_d\cdots\tau_1)$. If equality holds, every factor $\tau_s$ merges two cycles of the partial product $\tau_{s-1}\cdots\tau_1$. So the two numbers exchanged by $\tau_s$ lie in one cycle of $\tau_s\cdots\tau_1$, and every cycle of a partial product is contained in a cycle of the full product.
\end{proof}

\begin{lem}\label{lem:factorization}
  Let $\gamma=(1\,8\,4\,3)(2\,7\,5\,6)\in S_8$, and let $\tau_1,\dots,\tau_8$ be transpositions with $\tau_8\cdots\tau_1=\gamma$. If $t_{12}$, $t_{67}$ and $t_{78}$ all occur among them, then none of $t_{25},t_{35},t_{45},t_{36},t_{46}$ occurs.
\end{lem}

\begin{proof}
  Suppose that $t_{12}$, $t_{67}$, $t_{78}$ and one of these five transpositions occur. First suppose that some $\tau\in\{t_{35},t_{45},t_{36},t_{46}\}$ occurs. The transpositions $t_{12}$, $t_{78}$ and $\tau$ are disjoint, so \cref{lem:transpositions}(a) gives $\gamma=t_{12}t_{78}\tau\rho'$ with $\rho'$ a product of five transpositions. Then
  \[
    \rho'=\tau\,t_{78}t_{12}\gamma=\tau\,(1\,7\,5\,6)(2\,8\,4\,3).
  \]
  The two numbers exchanged by $\tau$ lie in different cycles of $(1\,7\,5\,6)(2\,8\,4\,3)$, one in $\{3,4\}$ and one in $\{5,6\}$. Hence $\rho'$ is an $8$-cycle, so $\operatorname{cyc}(\rho')=1$, and $\rho'$ is not a product of five transpositions by \cref{lem:transpositions}(b).

  Now suppose that $t_{25}$ is the only one of the five that occurs. By \cref{lem:transpositions}(a) applied to the disjoint transpositions $t_{25}$ and $t_{67}$, we get $\gamma=t_{25}t_{67}\rho'$ with $\rho'$ a product of six transpositions and
  \[
    \rho'=t_{67}t_{25}\gamma=(1\,8\,4\,3)(2\,6\,5\,7).
  \]
  This permutation has two cycles, so by \cref{lem:transpositions}(b) every factor of $\rho'$ exchanges two numbers in $\{1,3,4,8\}$ or two numbers in $\{2,5,6,7\}$. The same holds for $t_{25}$ and $t_{67}$. By \cref{lem:transpositions}(a), the subgroup generated by $\tau_1,\dots,\tau_8$ therefore preserves the set $\{1,3,4,8\}$, which is impossible because $t_{12}$ is one of the factors.
\end{proof}

The idea of the next proof is that, for a monomial $m$ with $u_0\cdot m=u_0g$ and for $1\le i\le4$, we have $u_i\cdot m=u_ig$ if and only if $\sigma_i(\alpha)<\sigma_i(\beta)$ for every pair of values $\alpha<\beta$ exchanged by $m$, starting from $u_0$.

\begin{prop}\label{prop:inequality}
  For every monomial $m$ of degree eight in $\cE_8$,
  \[
    \varphi_0(m)\le\varphi_1(m)+\varphi_2(m)+\varphi_3(m)+\varphi_4(m).
  \]
\end{prop}

\begin{proof}
  Since each $\varphi_i(m)$ is $0$ or $1$, it suffices to show that $\varphi_0(m)=1$ implies $\varphi_i(m)=1$ for some $1\le i\le4$. Suppose that $u_0\cdot m=u_0g$, and let $\alpha_s<\beta_s$ be the values exchanged by the $s$th letter, as in \cref{lem:coupling}. By the lemma, we have $t_{\alpha_8\beta_8}\cdots t_{\alpha_1\beta_1}u_0=u_0g$, so
  \[
    t_{\alpha_8\beta_8}\cdots t_{\alpha_1\beta_1}=u_0gu_0^{-1}=(1\,8\,4\,3)(2\,7\,5\,6)=\gamma.
  \]
  For $1\le i\le4$, \cref{lem:coupling} shows that $u_i\cdot m$ is either $\sigma_iu_0g=u_ig$ or $0$, and it is $0$ if and only if $\sigma_i(\alpha_s)>\sigma_i(\beta_s)$ for some $s$. For $i=1,2,3$, the only pair $\alpha<\beta$ with $\sigma_i(\alpha)>\sigma_i(\beta)$ is $\{7,8\}$, $\{1,2\}$ and $\{6,7\}$, respectively, and for $\sigma_4=13562478$, these pairs are $\{2,5\}$, $\{3,5\}$, $\{4,5\}$, $\{3,6\}$ and $\{4,6\}$. If $\varphi_1(m)=\cdots=\varphi_4(m)=0$, then the transpositions $t_{\alpha_s\beta_s}$ include $t_{78}$, $t_{12}$, $t_{67}$ and one of $t_{25},t_{35},t_{45},t_{36},t_{46}$. This contradicts \cref{lem:factorization}.
\end{proof}

We write
\[
  \psi=\varphi_1+\varphi_2+\varphi_3+\varphi_4-\varphi_0.
\]
Thus $\psi$ is a linear form on $\cE_8$, and \cref{prop:inequality} says that $\psi(m)\ge0$ for every monomial $m$ of degree eight.

\section{Proof of \texorpdfstring{\cref{thm:main}}{Theorem 1.2}}\label{sec:proof-main}

We compute $\psi$ on $\fS_{16723458}(\theta)$ and combine the result with \cref{prop:inequality}. The permutation $w=16723458$ is Grassmannian with descent at $3$, and $\lambda(w)=(4,4)$. By~\cite[(4.8)]{Mac91} and~\eqref{eq:JT}, in $\cE_8$, we have
\[
  \fS_w(\theta)=s_{(4,4)}(\theta_{[3]})=h_4(\theta_{[3]})^2-h_3(\theta_{[3]})\,h_5(\theta_{[3]}).
\]
In this section, we set $k=3$, so the low indices are $1,2,3$ and the high indices are $4,\dots,8$.

Fix $0\le i\le4$ and $3\le r\le5$, and write $u=u_i$ and $y=u_ig$. Then
\[
  \varphi_i\big(h_r(\theta_{[3]})\,h_{8-r}(\theta_{[3]})\big)=\sum_{v\in S_8}\ip{u\cdot h_r(\theta_{[3]})}{v}\,\ip{v\cdot h_{8-r}(\theta_{[3]})}{y}.
\]
For $r<3$ or $r>5$, one of $h_r(\theta_{[3]})$ and $h_{8-r}(\theta_{[3]})$ is zero by \cref{cor:pieri}. The case $r=5$ is not needed for $\fS_w(\theta)$, but it is used in the proof of \cref{lem:pairs}.

We call $v\in S_8$ \emph{admissible} for $(i,r)$ if $u(j)\le v(j)\le y(j)$ for every low index $j$, $y(c)\le v(c)\le u(c)$ for every high index $c$, and $v$ differs from $u$ at exactly $r$ high indices and from $y$ at exactly $8-r$ high indices. By \cref{lem:move} and the inequalities shown after it, every $v$ that contributes to the sum is admissible.

For every high index $c$, we have $y(c)<u(c)$, as one checks from \cref{tab:starts}. Let $v$ be admissible for $(i,r)$. Since $y(c)<u(c)$, every high index $c$ satisfies $v(c)\ne u(c)$ or $v(c)\ne y(c)$. These two conditions hold for $r$ and for $8-r$ of the five high indices, respectively, so exactly three high indices satisfy both and two satisfy only one. We call the latter \emph{single}. A single high index $c$ has $v(c)\in\{u(c),y(c)\}$, and every other high index $c$ satisfies $y(c)<v(c)<u(c)$. In particular, a high index $c$ with $u(c)-y(c)=1$ is single, and $v(c)\notin\{1,8\}$ for a high index $c$ that is not single. The number $r$ is three plus the number of single high indices $c$ with $v(c)=y(c)$. \Cref{tab:intervals} lists the intervals that contain the values of an admissible $v$.

\begin{lem}\label{lem:admissible}
  For $i=3,4$ and every $r$, there is no admissible $v$. For $i=0,1,2$, the admissible $v$ are exactly the permutations listed in \cref{tab:intermediate}.
\end{lem}

\begin{proof}
  Fix $i$, and let $v$ be admissible for some $r$. Each value below is forced by \cref{tab:intervals}, since $v$ takes a value in the interval of each position, an endpoint of the interval at a single high index, and a value strictly inside the interval at every other high index.

  For $i=3$ and for $i=4$, exactly two high indices $c$ have $u(c)-y(c)=1$, so they are the single ones. Their values $u(c)$ and $y(c)$ differ from $1$ and $8$. Hence $v$ takes the values $1$ and $8$ at low indices. Since $u(j)\le v(j)\le y(j)$ for every low index $j$, the value $1$ can occur only at a low index $j$ with $u(j)=1$, and the value $8$ only at a low index $j$ with $y(j)=8$. In both cases, each of these conditions holds only for $j=1$, so $v(1)$ would have to be both $1$ and $8$. Hence there is no admissible $v$.

  For $i=0$, the high index $8$ is single. The value $1$ lies in position $1$ or $7$, and in the latter case $7$ is single. The value $8$ lies in position $1$ or $6$, and in the latter case $6$ is single. Since $v(1)$ cannot be both values, the second single high index is $6$ or $7$. If it is $6$, then $7$ is not single, so $v(1)=1$, $v(6)=8$ and $v(7)=2$. Then $v(4)=6$ and $v(2)=5$, and the remaining values $3,4,7$ give $v(3)=7$ and $\{v(5),v(8)\}=\{3,4\}$. If it is $7$, then $6$ is not single, so $v(1)=8$ and $v(7)=1$. Then $v(4)=6$ and $v(2)=5$. The value $2$ fits only in position $3$, and then the value $7$ fits only in position $6$, so $v(3)=2$, $v(6)=7$ and $\{v(5),v(8)\}=\{3,4\}$.

  For $i=1$, the high index $8$ is single, and we distinguish cases by the second single high index $c$. The value $8$ lies in position $3$ or $4$, and the value $1$ lies in position $1$ or $7$.
  \begin{itemize}
    \item If $c=4$ and $v(4)=8$, then $v(7)=2$ and $v(1)=1$. The value $7$ fits only in positions $1$ and $3$, so $v(3)=7$, $\{v(2),v(6)\}=\{5,6\}$ and $\{v(5),v(8)\}=\{3,4\}$.
    \item If $c=4$ and $v(4)=5$, then $v(3)=8$, $v(7)=2$, $v(1)=1$ and $v(2)=6$, and no value in $\{5,6\}$ is left for $v(6)$.
    \item If $c=5$, then $v(7)=2$ and $v(1)=1$, so $v(5)=6$, $v(6)=5$, and no value in $\{5,6\}$ is left for $v(2)$.
    \item If $c=6$, then $v(7)=2$, $v(1)=1$ and $v(3)=8$. If $v(6)=7$, then $v(4)=6$, $v(2)=5$ and $\{v(5),v(8)\}=\{3,4\}$. If $v(6)=4$, then $v(8)=3$, $v(5)=5$, $v(2)=6$ and $v(4)=7$.
    \item If $c=7$, then $v(3)=8$. If $v(7)=3$, then $v(1)=1$, $v(8)=4$ and $v(5)=5$, and $v(2)$ and $v(6)$ would both have to be $6$. If $v(7)=1$, then the value $2$ fits only in position $1$, so $v(1)=2$. Positions $2$ and $6$ take the values $5$ and $6$, so $v(4)=7$, $\{v(2),v(6)\}=\{5,6\}$ and $\{v(5),v(8)\}=\{3,4\}$.
  \end{itemize}

  For $i=2$, the high indices $7$ and $8$ are single, so $v(4)=6$. Since $5$ and $6$ are not single, the values $1$ and $8$ lie in positions $3$ and $1$. Then $v(2)=5$ and $v(6)=7$, and the values $2,3,4$ go to positions $5,7,8$ with $v(7)\in\{2,3\}$ and $v(8)\in\{3,4\}$, in three ways.

  In each case, the permutations obtained are those in \cref{tab:intermediate}. Conversely, each of them takes its values in the intervals of \cref{tab:intervals}, strictly inside them at the three high indices that are not single, so it is admissible for $r$ equal to three plus the number of single high indices $c$ with $v(c)=y(c)$, as listed in \cref{tab:intermediate}.
\end{proof}

\begin{table}[ht]
  \centering
  \begin{tabular}{c|ccc|ccccc}
    \toprule
    & \multicolumn{3}{c|}{low indices} & \multicolumn{5}{c}{high indices}\\
    $i$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$\\
    \midrule
    $0$ & $1$--$8$ & $5$--$6$ & $2$--$7$ & $5$--$7$ & $2$--$6$ & $4$--$8$ & $1$--$3$ & $3$--$4$\\
    $1$ & $1$--$7$ & $5$--$6$ & $2$--$8$ & $5$--$8$ & $2$--$6$ & $4$--$7$ & $1$--$3$ & $3$--$4$\\
    $2$ & $2$--$8$ & $5$--$6$ & $1$--$7$ & $5$--$7$ & $1$--$6$ & $4$--$8$ & $2$--$3$ & $3$--$4$\\
    $3$ & $1$--$8$ & $5$--$7$ & $2$--$6$ & $5$--$6$ & $2$--$7$ & $4$--$8$ & $1$--$3$ & $3$--$4$\\
    $4$ & $1$--$8$ & $2$--$4$ & $3$--$7$ & $2$--$7$ & $3$--$4$ & $6$--$8$ & $1$--$5$ & $5$--$6$\\
    \bottomrule
  \end{tabular}
  \caption{For $u=u_i$ and $y=u_ig$, the intervals $\{u(j),\dots,y(j)\}$ for the low indices $j=1,2,3$ and $\{y(c),\dots,u(c)\}$ for the high indices $c=4,\dots,8$, written as their two endpoints joined by a dash. Each value of an admissible $v$ for $(i,r)$ lies in the interval of its position.}
  \label{tab:intervals}
\end{table}

\begin{table}[ht]
  \centering
  \small
  \begin{tabular}{ccclll}
    \toprule
    $i$ & $r$ & $v$ & $v^{-1}u_i$ & $(u_ig)^{-1}v$\\
    \midrule
    $0$ & $3$ & $15763824$ & $(3\,7\,5\,4)$ & $(1\,7\,5\,8\,6)(2\,4)$\\
        & $4$ & $15764823$ & $(3\,7\,8\,5\,4)$ & $(1\,7\,5\,6)(2\,4)$\\
        & $4$ & $85263714$ & $(1\,7\,5\,4\,6)$ & $(2\,4)(3\,5\,8\,6)$\\
        & $5$ & $85264713$ & $(1\,7\,8\,5\,4\,6)$ & $(2\,4)(3\,5\,6)$\\
    \midrule
    $1$ & $3$ & $15863724$ & $(3\,7\,5\,4)$ & $(1\,7\,5\,8\,6)(2\,4)$\\
        & $3$ & $15783624$ & $(3\,7\,5\,6)$ & $(1\,7\,5\,8\,6\,2\,4\,3)$\\
        & $3$ & $16783524$ & $(2\,6\,3\,7\,5)$ & $(1\,7\,5\,8\,6\,4\,3)$\\
        & $4$ & $15864723$ & $(3\,7\,8\,5\,4)$ & $(1\,7\,5\,6)(2\,4)$\\
        & $4$ & $15784623$ & $(3\,7\,8\,5\,6)$ & $(1\,7\,5\,6\,2\,4\,3)$\\
        & $4$ & $16784523$ & $(2\,6\,3\,7\,8\,5)$ & $(1\,7\,5\,6\,4\,3)$\\
        & $4$ & $26873514$ & $(1\,7\,5\,2\,6\,4\,3)$ & $(1\,5\,8\,6\,4)$\\
        & $4$ & $25873614$ & $(1\,7\,5\,6\,4\,3)$ & $(1\,5\,8\,6\,2\,4)$\\
        & $5$ & $16875423$ & $(2\,5)(3\,7\,8\,6\,4)$ & $(1\,7\,5\,4)$\\
        & $5$ & $26874513$ & $(1\,7\,8\,5\,2\,6\,4\,3)$ & $(1\,5\,6\,4)$\\
        & $5$ & $25874613$ & $(1\,7\,8\,5\,6\,4\,3)$ & $(1\,5\,6\,2\,4)$\\
    \midrule
    $2$ & $3$ & $85162734$ & $(1\,5\,4\,6)$ & $(2\,4)(3\,5\,7\,8\,6)$\\
        & $4$ & $85163724$ & $(1\,7\,5\,4\,6)$ & $(2\,4)(3\,5\,8\,6)$\\
        & $5$ & $85164723$ & $(1\,7\,8\,5\,4\,6)$ & $(2\,4)(3\,5\,6)$\\
    \bottomrule
  \end{tabular}
  \caption{The admissible permutations $v$ for $0\le i\le2$ and $3\le r\le5$, with the cycles of length at least two of $v^{-1}u_i$ and $(u_ig)^{-1}v$, each written starting from its smallest number. These cycles are those of \cref{lem:move} for the pairs $(u_i,v)$ and $(v,u_ig)$. The rows in which no cycle contains two of the indices $1,2,3$ are those counted in \cref{prop:coefficients}.}
  \label{tab:intermediate}
\end{table}

\begin{prop}\label{prop:coefficients}
  We have
  \[
    (\varphi_0,\dots,\varphi_4)\big(h_4(\theta_{[3]})^2\big)=(2,1,1,0,0)
  \]
  and
  \[
    (\varphi_0,\dots,\varphi_4)\big(h_3(\theta_{[3]})\,h_5(\theta_{[3]})\big)=(1,1,1,0,0).
  \]
  Consequently, $(\varphi_0,\dots,\varphi_4)(s_{(4,4)}(\theta_{[3]}))=(1,0,0,0,0)$, and $\psi(s_{(4,4)}(\theta_{[3]}))=-1$.
\end{prop}

\begin{proof}
  By \cref{lem:move}, $\varphi_i(h_r(\theta_{[3]})\,h_{8-r}(\theta_{[3]}))$ is the number of admissible $v$ for $(i,r)$ such that conditions (i) and (ii) of that lemma hold for the pair $(u_i,v)$ with $r$ and for the pair $(v,u_ig)$ with $8-r$. Admissibility gives (i) for both pairs, so, as shown after \cref{lem:move}, (ii) holds for a pair if and only if no cycle contains two low indices. By \cref{lem:admissible}, these $v$ are the rows of \cref{tab:intermediate} in which no cycle contains two of the indices $1,2,3$. Counting these rows for $r=4$ and $r=3$ gives the stated values.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
  Suppose that $s_{(4,4)}(\theta_{[3]})\in\Eplus{8}$. Since this element is homogeneous of degree eight, $s_{(4,4)}(\theta_{[3]})=\sum_m\xi_mm$ with rational $\xi_m\ge0$, where $m$ runs over the monomials of degree eight. By Propositions~\labelcref{prop:inequality} and~\labelcref{prop:coefficients},
  \[
    -1=\psi(s_{(4,4)}(\theta_{[3]}))=\sum_m\xi_m\psi(m)\ge0,
  \]
  which is a contradiction.
\end{proof}

\begin{rmk}\label{rmk:real}
  The forms $\varphi_i$ extend linearly to $\cE_8\otimes_\QQ\mathbb R$ and $\cE_8\otimes_\QQ\mathbb C$, so the same argument shows that $s_{(4,4)}(\theta_{[3]})$ is not a nonnegative real combination of monomials.
\end{rmk}

\begin{rmk}\label{rmk:computations}
  The permutation $g$ is $\pi(m)$ for the word $m=[14][15][16][24][27][28][26][35]$, which has coefficient $-1$ in the expansion of $s_{(4,4)}(\theta_{[3]})=h_4(\theta_{[3]})^2-h_3(\theta_{[3]})\,h_5(\theta_{[3]})$ given by \cref{cor:pieri}. For this $g$, we found $u_0,\dots,u_4$ by a computer search for an inequality of the form in \cref{prop:inequality} with $\varphi_0(s_{(4,4)}(\theta_{[3]}))>0$ and $\varphi_i(s_{(4,4)}(\theta_{[3]}))=0$ for $1\le i\le4$. The proofs in this paper do not depend on this search.
\end{rmk}

\section{Partitions with two parts}\label{sec:family}

In this section, we prove \cref{thm:family}, \cref{cor:sharp} and \cref{cor:conjugate}. We first define two kinds of maps between Fomin--Kirillov algebras of different sizes that preserve nonnegative combinations of monomials. The first restricts to a set of indices, and the second deletes an index that occurs in exactly one letter. \Cref{sec:lifting,sec:pairs} evaluate the composite of these maps with $\psi$ on products of complete homogeneous symmetric polynomials.

\subsection{Restriction to a set of indices}\label{sec:restriction}

Let $S\subseteq[n]$ with $|S|=n'$, and let $\iota\colon S\to[n']$ be the increasing bijection. Define $\res_S\colon\cE_n\to\cE_{n'}$ on generators by $[ij]\mapsto[\iota(i)\iota(j)]$ if $i,j\in S$ and $[ij]\mapsto0$ otherwise.

\begin{lem}\label{lem:restriction}
  The map $\res_S$ is a well-defined algebra homomorphism, and $\res_S(\Ep)\subseteq\Eplus{n'}$. Moreover, $\res_S(\theta_i)=\theta_{\iota(i)}$ for $i\in S$ and $\res_S(\theta_i)=0$ for $i\notin S$.
\end{lem}

\begin{proof}
  Each term of a defining relation uses all the indices of that relation. Hence a relation is mapped to zero if one of its indices lies outside $S$, and to a defining relation of $\cE_{n'}$ otherwise. Since $\iota$ is increasing, monomials are mapped to monomials or to zero. The last assertion follows from the definition of $\theta_i$.
\end{proof}

\subsection{Deleting an index that occurs once}\label{sec:deletion}

Let $n\ge2$ and $q\in[n-1]$. For a word $m$ in the symbols $[ij]$ with $i<j\le n$, define $\delta_{n,q}(m)$ as follows. If $n$ occurs in exactly one letter of $m$, write $m=m'[in]m''$, where $m'$ and $m''$ do not involve $n$. If moreover $\pi(m'')(q)=i$, put $\delta_{n,q}(m)=m'm''$, a monomial of $\cE_{n-1}$. In all other cases, put $\delta_{n,q}(m)=0$. If both conditions hold, so that $\delta_{n,q}(m)=m'm''$, we say that $m$ \emph{survives} $\delta_{n,q}$, and otherwise that $\delta_{n,q}$ \emph{kills} $m$.

\begin{lem}\label{lem:deletion}
  The map $\delta_{n,q}$ extends linearly to a well-defined map $\cE_n\to\cE_{n-1}$, and $\delta_{n,q}(\Ep)\subseteq\Eplus{n-1}$.
\end{lem}

\begin{proof}
  We must show that $\delta_{n,q}(m_1\eta m_2)$ lies in the defining ideal of $\cE_{n-1}$ for all monomials $m_1$, $m_2$ and every generator $\eta$ of the defining ideal of $\cE_n$.

  First suppose that $\eta$ does not involve $n$. If $n$ does not occur exactly once in $m_1m_2$, then every term of $m_1\eta m_2$ is killed. Otherwise the letter containing $n$ lies in $m_1$ or in $m_2$. All terms of $\eta$ have the same permutation $\pi$, so the condition in the definition of $\delta_{n,q}$ holds either for all terms of $m_1\eta m_2$ or for none. If it holds for all terms, then $\delta_{n,q}(m_1\eta m_2)=\bar m_1\eta\bar m_2$, where $\bar m_1$ and $\bar m_2$ are $m_1$ and $m_2$ with the letter containing $n$ deleted. Otherwise $\delta_{n,q}(m_1\eta m_2)=0$.

  Now suppose that $\eta$ involves $n$. Then every term of $\eta$ contains $n$. If $m_1$ or $m_2$ involves $n$, then every term of $m_1\eta m_2$ is killed, so assume that they do not. If $\eta=[kn]^2$, then $m_1\eta m_2$ is killed. If $\eta=[kn][ij]-[ij][kn]$ with $\{i,j\}\cap\{k,n\}=\varnothing$, the conditions for the two terms are $t_{ij}\pi(m_2)(q)=k$ and $\pi(m_2)(q)=k$. They are equivalent because $t_{ij}$ fixes $k$, and if they hold, then $\delta_{n,q}$ maps the two terms to $m_1[ij]m_2$ and $-m_1[ij]m_2$. Since $n$ is the largest index, the remaining generators are the relations~\eqref{eq:triangle} in which $n$ is the largest index, and in each of them exactly one of the three terms contains $n$ twice. For $\eta=[ij][jn]-[jn][in]-[in][ij]$, the other two terms of $m_1\eta m_2$ are $m_1[ij][jn]m_2$ and $-m_1[in][ij]m_2$, with the conditions $\pi(m_2)(q)=j$ and $t_{ij}\pi(m_2)(q)=i$. These are equivalent, and if they hold, then $\delta_{n,q}$ maps the two terms to $m_1[ij]m_2$ and $-m_1[ij]m_2$. For $\eta=[jn][ij]-[in][jn]-[ij][in]$, the other two terms are $m_1[jn][ij]m_2$ and $-m_1[ij][in]m_2$, with the equivalent conditions $t_{ij}\pi(m_2)(q)=j$ and $\pi(m_2)(q)=i$, and if they hold, then again $\delta_{n,q}$ maps them to $m_1[ij]m_2$ and $-m_1[ij]m_2$. In each of these three cases, if the common condition fails, then $\delta_{n,q}$ kills both terms. Since $\delta_{n,q}$ maps monomials to monomials or to zero, $\delta_{n,q}(\Ep)\subseteq\Eplus{n-1}$.
\end{proof}

The map $\delta_{n,q}$ can be written with the operators $\nabla_{ab}$ of~\cite{BLM16}, which act on $\cE_n$ from the right and are also described in~\cite{Liu15}. For a word $m$, the element $(m)\nabla_{qn}$ is a signed sum of the words obtained from $m$ by deleting one letter, and $\res_{[n-1]}$ maps those that still contain $n$ to zero. If $n$ does not occur in $m$, then $(m)\nabla_{qn}=0$, and if $n$ occurs in two or more letters, then every term still contains $n$. If $n$ occurs only in the letter $[in]$ of $m=m'[in]m''$, then the coefficient of $m'm''$ is $1$ if $\pi(m'')(q)=i$ and $0$ otherwise. Hence $\delta_{n,q}(m)=\res_{[n-1]}\big((m)\nabla_{qn}\big)$ for every word $m$.

\subsection{Preimages under the deletion maps}\label{sec:lifting}

In \cref{sec:lifting,sec:pairs}, we take $k=3$, so the low indices are $1,2,3$. Let $N\ge8$ and $q_9,\dots,q_N\in[8]$. Put
\begin{equation}\label{eq:delta}
  \delta=\delta_{9,q_9}\circ\delta_{10,q_{10}}\circ\cdots\circ\delta_{N,q_N}\colon\cE_N\to\cE_8,
\end{equation}
which is the identity when $N=8$. A word $\widehat m$ \emph{survives} $\delta$ if it survives $\delta_{N,q_N}$, the resulting word survives $\delta_{N-1,q_{N-1}}$, and so on down to $\delta_{9,q_9}$. In this case, $\delta(\widehat m)$ is the word obtained from $\widehat m$ by these deletions, and otherwise $\delta(\widehat m)=0$.

By \cref{cor:pieri}, a product $h_r(\theta_{[3]})\,h_{r'}(\theta_{[3]})$ in $\cE_N$ is the sum of the words $\widehat m_1\widehat m_2$ with $\widehat m_1\in\cH_{3,N}(r)$ and $\widehat m_2\in\cH_{3,N}(r')$. We determine which of these words survive $\delta$, and their images under $\delta$.

Let $0\le r_1\le8$, put $r_2=8-r_1$, and let $m_1\in\cH_{3,8}(r_1)$ and $m_2\in\cH_{3,8}(r_2)$. Let $i$ be a low index, and let $[ic_1]\cdots[ic_f]$ with $f\ge0$ be the block of $i$ in $m_1$. Inserting a letter $[i\ell]$ with $9\le\ell\le N$ into $m_1$ gives a word in $\cH_{3,N}(r_1+1)$ if and only if the letter is placed just before one of these $f$ letters or at the end of the block. We call these $f+1$ places the \emph{slots} of $m_1$ for $i$, or the \emph{$i$-slots} of $m_1$, and we define the $i$-slots of $m_2$ in the same way.

An $i$-slot splits the word $m_1m_2$ as $m'm''$, where $m''$ consists of the letters after the slot. The \emph{color} of the slot is $\pi(m'')^{-1}(i)$. For $9\le\ell\le N$ and $q\in[8]$, inserting $[i\ell]$ into the slot gives the word $m'[i\ell]m''$, which survives $\delta_{\ell,q}$ if and only if $\pi(m'')(q)=i$, that is, if and only if $q$ is the color of the slot. We write $U_1$ and $U_2$ for the sets of colors of the slots of $m_1$ and of $m_2$, respectively.

To compute colors, we \emph{follow} a number $j\in[N]$ through a monomial $m$, that is, we apply the letters of $m$ to $j$ from left to right, where each letter exchanges its two indices and fixes the other numbers. The resulting number is $\pi(m)^{-1}(j)$. Thus the color of an $i$-slot is the number obtained by following $i$ through the letters after the slot. For $r\ge0$ and a monomial $m\in\cH_{3,N}(r)$, let $R(m)$ be the set consisting of $1,2,3$ and the high indices that occur in $m$.

\begin{lem}\label{lem:colors}
  Let $i$ be a low index. In $m_1$, the $i$-slot just before a letter $[ic]$ has color $\pi(m_2)^{-1}(c)$, and the last $i$-slot has color $\pi(m_2)^{-1}(i)$. In $m_2$, the $i$-slot just before a letter $[ic]$ has color $c$, and the last $i$-slot has color $i$. Hence different slots of $m_1$ have different colors, and $U_1=\pi(m_2)^{-1}(R(m_1))$. Similarly, different slots of $m_2$ have different colors, and $U_2=R(m_2)$.
\end{lem}

\begin{proof}
  Since the high indices of $m_1$ are distinct, a letter $[ic]$ of $m_1$ is the only letter of $m_1$ that involves $c$. The letters after the block of $i$ lie in blocks of larger low indices, so they do not involve $i$. Hence, when we follow $i$ from the $i$-slot just before $[ic]$, the letter $[ic]$ moves $i$ to $c$, and the later letters of $m_1$ fix $c$. When we follow $i$ from the last $i$-slot, the later letters of $m_1$ fix $i$. Following through $m_2$ then gives the stated colors, and the same argument without $m_2$ applies to the $i$-slots of $m_2$. Each high index of $m_1$ occurs in exactly one letter, and each low index has exactly one block, so the numbers $c$ and $i$ obtained in this way run over $R(m_1)$, each exactly once, and similarly for $m_2$. Since $\pi(m_2)^{-1}$ is injective, this proves the remaining assertions.
\end{proof}

For example, let $m_1=[15][14][16]$ and $m_2=[24][35][37][38][36]$, so that $\pi(m_2)=14623857$. When we follow $1$ from the $1$-slot of $m_1$ just before $[14]$, the letter $[14]$ moves $1$ to $4$, the letter $[24]$ moves $4$ to $2$, and the other letters fix $2$. Hence this slot has color $2$. We draw each slot as a box containing its color given by \cref{lem:colors}, and we leave wider spaces between the blocks of $1$, $2$ and $3$. This gives
\[
  \begin{aligned}
    m_1&\colon\ \slot{7}[15]\slot{2}[14]\slot{3}[16]\slot{1}\quad\slot{4}\quad\slot{5}\\
    m_2&\colon\ \slot{1}\quad\slot{4}[24]\slot{2}\quad\slot{5}[35]\slot{7}[37]\slot{8}[38]\slot{6}[36]\slot{3}.
  \end{aligned}
\]
Slots for different low indices can lie at the same place of the word. Here, the three slots at the end of $m_1$ are a $1$-slot, a $2$-slot and a $3$-slot, with the colors $1$, $4$ and $5$. Thus $U_1=[8]\setminus\{6,8\}$ and $U_2=[8]$.

Let $d_1,d_2\ge0$ with $d_1+d_2=N-8$. A \emph{lift} of $(m_1,m_2)$ is a pair $(\widehat m_1,\widehat m_2)\in\cH_{3,N}(r_1+d_1)\times\cH_{3,N}(r_2+d_2)$ such that deleting from $\widehat m_1$ and $\widehat m_2$ the letters that involve $9,\dots,N$ gives $m_1$ and $m_2$, respectively. Every letter of $\widehat m_1$ and $\widehat m_2$ has the form $[ic]$ with a low index $i$ and a high index $c$, so the deleted letters are the letters $[i\ell]$ with $9\le\ell\le N$. Hence a lift is obtained from $(m_1,m_2)$ by inserting $N-8$ such letters, each $[i\ell]$ into an $i$-slot, with distinct high indices in each of $\widehat m_1$ and $\widehat m_2$. We call $\ell$ the \emph{label} of an inserted letter $[i\ell]$. Several letters can be inserted into the same slot, in some order. We say that a lift $(\widehat m_1,\widehat m_2)$ \emph{survives} $\delta$ if the word $\widehat m_1\widehat m_2$ survives $\delta$.

\begin{lem}\label{lem:survive}
  Let $(\widehat m_1,\widehat m_2)$ be a lift of $(m_1,m_2)$. If the word $\widehat m_1\widehat m_2$ survives $\delta$, then $\delta(\widehat m_1\widehat m_2)$ is the word $m_1m_2$. The word $\widehat m_1\widehat m_2$ survives $\delta$ if and only if the following hold.
  \begin{enumerate}[label=(\alph*)]
    \item Each of $9,\dots,N$ is the label of exactly one inserted letter.
    \item For every $\ell$, the letter with label $\ell$ lies in a slot of color $q_\ell$.
    \item For every color, the labels of the letters in slots of that color increase from left to right in $\widehat m_1\widehat m_2$.
  \end{enumerate}
\end{lem}

\begin{proof}
  For $N=8$, the lift is $(m_1,m_2)$ and $\delta$ is the identity, so there is nothing to prove. Let $N\ge9$. If $\widehat m_1\widehat m_2$ survives $\delta$, then each $\delta_{\ell,q_\ell}$ deletes the only letter that contains $\ell$. These are the inserted letters, so $\delta(\widehat m_1\widehat m_2)$ is the word $m_1m_2$. If some $\ell\ge9$ does not occur exactly once, then it does not occur exactly once when $\delta_{\ell,q_\ell}$ is applied, and the word is killed. Thus we may assume that each $\ell$ occurs in exactly one inserted letter $[i_\ell\ell]$, and write $\widehat m=\widehat m_1\widehat m_2=\widehat m'[i_NN]\widehat m''$.

  The condition for $\delta_{N,q_N}$ is that following $i_N$ through $\widehat m''$ ends at $q_N$. An inserted letter $[i_\ell\ell]$ in $\widehat m''$ changes the followed number only if this number is $i_\ell$, since it cannot be $\ell$ before the only letter that contains $\ell$. In that case, the number becomes $\ell$ and stays $\ell$, since $\ell$ occurs only once, and the condition fails. Let $q'$ be the color of the slot of $[i_NN]$. As long as no inserted letter changes it, the followed number agrees with the number obtained by following $i_N$ through the letters of $m_1m_2$ after this slot, which ends at $q'$. Let $[i_\ell\ell]$ be an inserted letter in $\widehat m''$ such that no earlier inserted letter changes the followed number, and let $j$ be this number at the slot of $[i_\ell\ell]$. Following $j$ and $i_\ell$ through the letters of $m_1m_2$ after this slot ends at $q'$ and at the color of this slot, respectively. Since following through a fixed word is a permutation, $j=i_\ell$ if and only if these two colors are equal. The letters inserted into the same slot after $[i_NN]$ lie in $\widehat m''$ and also have color $q'$. Hence $\widehat m$ survives $\delta_{N,q_N}$ if and only if $q'=q_N$ and no inserted letter after $[i_NN]$ lies in a slot of color $q_N$.

  After this deletion, we have a lift of $(m_1,m_2)$ with $N-1$ in place of $N$, with the same slots and colors. By induction on $N$, $\widehat m$ survives $\delta$ if and only if, for every $\ell$, the slot of $[i_\ell\ell]$ has color $q_\ell$ and no letter $[i_{\ell'}\ell']$ with $\ell'<\ell$ and $q_{\ell'}=q_\ell$ occurs after $[i_\ell\ell]$. These are conditions~(b) and~(c).
\end{proof}

Let $\mu\in\ZZ_{\ge0}^8$ be the vector with entries $\mu_j=\#\{\ell\mid q_\ell=j\}$. For $J\subseteq[8]$ and an integer $d$, we write $h_d(x_J)$ for the complete homogeneous symmetric polynomial of degree $d$ in the variables $x_j$ with $j\in J$, where $h_d(x_J)=0$ for $d<0$, and $[x^\mu]$ for the coefficient of $x^\mu=x_1^{\mu_1}\cdots x_8^{\mu_8}$.

\begin{lem}\label{lem:count}
  Let $d_1+d_2=N-8$. The number of lifts $(\widehat m_1,\widehat m_2)\in\cH_{3,N}(r_1+d_1)\times\cH_{3,N}(r_2+d_2)$ of $(m_1,m_2)$ for which $\widehat m_1\widehat m_2$ survives $\delta$ is
  \[
    [x^\mu]\,h_{d_1}(x_{U_1})\,h_{d_2}(x_{U_2}).
  \]
\end{lem}

\begin{proof}
  A lift that satisfies condition~(a) of \cref{lem:survive} is determined by the multiset of slots of $m_1$ receiving $d_1$ letters, the multiset of slots of $m_2$ receiving $d_2$ letters, and the assignment of the labels $9,\dots,N$ to the inserted letters. By \cref{lem:survive}, given the two multisets, there is exactly one assignment for which $\widehat m_1\widehat m_2$ survives $\delta$ if the colors of the chosen slots, counted with multiplicity, are given by $\mu$, and there is none otherwise. By \cref{lem:colors}, the multisets of $d_1$ slots of $m_1$ correspond to the monomials of degree $d_1$ in the variables $x_j$ with $j\in U_1$, by recording colors, and similarly for $m_2$. The number of choices is therefore $[x^\mu]h_{d_1}(x_{U_1})h_{d_2}(x_{U_2})$.
\end{proof}

For example, take $N=9$, $q_9=6$, $m_1=[15][14][16]$ and $m_2=[24][35][37][38][36]$. Since $6\notin U_1$, no lift with $d_1=1$ survives $\delta$. For $d_2=1$, exactly one lift survives. It is obtained by inserting $[39]$ into the $3$-slot just before $[36]$, which has color $6$.

\subsection{Pairs of monomials in \texorpdfstring{$\cE_8$}{E8}}\label{sec:pairs}

A monomial in $\cH_{3,8}(r_1)$ uses $r_1$ distinct high indices, so $r_1\le5$. Hence, if $m_1\in\cH_{3,8}(r_1)$ and $m_2\in\cH_{3,8}(8-r_1)$, then $r_1\in\{3,4,5\}$.

\begin{lem}\label{lem:pairs}
  The pairs $(m_1,m_2)\in\cH_{3,8}(r_1)\times\cH_{3,8}(8-r_1)$ with $r_1\in\{3,4,5\}$ and $\varphi_i(m_1m_2)=1$ for some $i\in\{0,\dots,4\}$ are the six pairs in \cref{tab:pairs}. For each of them, $\varphi_i(m_1m_2)=1$ if and only if $i$ is listed in its row.
\end{lem}

\begin{proof}
  Let $(m_1,m_2)$ be such a pair with $u_i\cdot m_1m_2=u_ig$, and put $v=u_i\cdot m_1$, so that $v\cdot m_2=u_ig$. As in the proof of \cref{prop:coefficients}, $v$ is in a row of \cref{tab:intermediate} with $r=r_1$ in which no cycle contains two of the indices $1,2,3$, and by \cref{lem:move} these cycles determine $m_1$ and $m_2$. Conversely, each such row gives a pair. This gives \cref{tab:pairs}, where a pair that occurs for two values of $i$ is listed once. The sets $U_1$ and $U_2$ are computed as in the example after \cref{lem:colors}.
\end{proof}

\begin{table}[ht]
  \centering
  \begin{tabular}{cllcccc}
    \toprule
    $r_1$ & $m_1$ & $m_2$ & $i$ & $[8]\setminus U_1$ & $[8]\setminus U_2$ & $\psi(m_1m_2)$\\
    \midrule
    $3$ & $[37][35][34]$ & $[17][15][18][16][24]$ & $0,1$ & $\{1,6\}$ & $\varnothing$ & $0$\\
    $3$ & $[15][14][16]$ & $[24][35][37][38][36]$ & $2$ & $\{6,8\}$ & $\varnothing$ & $1$\\
    $4$ & $[17][15][14][16]$ & $[24][35][38][36]$ & $0,2$ & $\{6\}$ & $\{7\}$ & $0$\\
    $4$ & $[37][38][35][34]$ & $[17][15][16][24]$ & $0,1$ & $\{1\}$ & $\{8\}$ & $0$\\
    $5$ & $[17][18][15][14][16]$ & $[24][35][36]$ & $0,2$ & $\varnothing$ & $\{7,8\}$ & $0$\\
    $5$ & $[25][37][38][36][34]$ & $[17][15][14]$ & $1$ & $\varnothing$ & $\{6,8\}$ & $1$\\
    \bottomrule
  \end{tabular}
  \caption{The pairs of \cref{lem:pairs}, the values of $i$ with $\varphi_i(m_1m_2)=1$, the complements of the sets $U_1$ and $U_2$ of \cref{lem:colors}, and the value of $\psi$.}
  \label{tab:pairs}
\end{table}

We now combine \cref{lem:count,lem:pairs}.

\begin{lem}\label{lem:evaluation}
  Let $N\ge8$ and $q_9,\dots,q_N\in[8]$, let $\delta$ be the map~\eqref{eq:delta}, let $\mu_j=\#\{\ell\mid q_\ell=j\}$ for $j\in[8]$, and put $U=[8]\setminus\{6,8\}$. For $r,r'\ge0$ with $r+r'=N$, in $\cE_N$, we have
  \[
    \psi\big(\delta(h_r(\theta_{[3]})\,h_{r'}(\theta_{[3]}))\big)=[x^\mu]\big(h_{r-3}(x_U)\,h_{r'-5}(x_{[8]})+h_{r-5}(x_{[8]})\,h_{r'-3}(x_U)\big).
  \]
\end{lem}

\begin{proof}
  By \cref{cor:pieri}, $h_r(\theta_{[3]})\,h_{r'}(\theta_{[3]})$ is the sum of $\widehat m_1\widehat m_2$ over all $(\widehat m_1,\widehat m_2)\in\cH_{3,N}(r)\times\cH_{3,N}(r')$. The words $\widehat m_1\widehat m_2$ that do not survive $\delta$ contribute zero. If $\widehat m_1\widehat m_2$ survives $\delta$, then, as in the proof of \cref{lem:survive}, each of $9,\dots,N$ occurs in exactly one letter of $\widehat m_1\widehat m_2$. Deleting these letters gives a pair $(m_1,m_2)\in\cH_{3,8}(r_1)\times\cH_{3,8}(r_2)$ with $r_1\in\{3,4,5\}$ and $r_2=8-r_1$. Then $(\widehat m_1,\widehat m_2)$ is a lift of $(m_1,m_2)$ with $d_1=r-r_1$ and $d_2=r'-r_2$, and there are no such lifts if $r-r_1<0$ or $r'-r_2<0$. By \cref{lem:survive}, $\delta(\widehat m_1\widehat m_2)$ is the word $m_1m_2$. Grouping the pairs $(\widehat m_1,\widehat m_2)$ in this way and using \cref{lem:count}, we get
  \[
    \psi\big(\delta(h_r(\theta_{[3]})\,h_{r'}(\theta_{[3]}))\big)=\sum_{r_1=3}^5\ \sum_{(m_1,m_2)}[x^\mu]\,h_{r-r_1}(x_{U_1})\,h_{r'-r_2}(x_{U_2})\,\psi(m_1m_2),
  \]
  where $r_2=8-r_1$ and the inner sum runs over $(m_1,m_2)\in\cH_{3,8}(r_1)\times\cH_{3,8}(r_2)$. By \cref{lem:pairs}, only the two pairs in \cref{tab:pairs} with $\psi(m_1m_2)=1$ contribute. For the pair with $r_1=3$, we have $U_1=U$ and $U_2=[8]$, and for the pair with $r_1=5$, we have $U_1=[8]$ and $U_2=U$.
\end{proof}

\subsection{Proofs of \texorpdfstring{\cref{thm:family}}{Theorem 1.3} and \texorpdfstring{\cref{cor:sharp}}{Corollary 1.4}}\label{sec:proof-family}

We combine the restriction maps with \cref{lem:evaluation}.

\begin{proof}[Proof of \cref{thm:family}]
  We first reduce to $k=3$ and $n=a+b$. Put $N=a+b$ and $S=\{1,2,3\}\cup\{k+1,\dots,k+N-3\}$, which is a subset of $[n]$ with $N$ elements because $n\ge N+k-3$. By \cref{lem:restriction}, $\res_S$ maps $s_{(a,b)}(\theta_1,\dots,\theta_k)$ to $s_{(a,b)}(\theta_1,\theta_2,\theta_3,0,\dots,0)=s_{(a,b)}(\theta_{[3]})\in\cE_N$, and it maps $\Ep$ into $\Eplus{N}$. So it suffices to show that $s_{(a,b)}(\theta_{[3]})$ does not lie in $\Eplus{N}$.

  We choose $q_9,\dots,q_N$ so that only the last term of the formula below has a nonzero coefficient of $x^\mu$. By \cref{tab:pairs}, the color $6$ lies outside $U_1$ for one of the two pairs with $\psi=1$ and outside $U_2$ for the other, while the color $1$ lies in all four of these sets. Let $q_\ell=1$ for $9\le \ell\le b+4$ and $q_\ell=6$ for $b+5\le \ell\le N$, so that $x^\mu=x_1^{b-4}x_6^{a-4}$. Let $\delta$ be the map~\eqref{eq:delta}. By \cref{lem:deletion}, $\delta$ is a well-defined linear map, so $\psi\circ\delta$ is a linear form on $\cE_N$. For a monomial $m$ of degree $N$, $\delta(m)$ is zero or a monomial of degree eight, so $\psi(\delta(m))\ge0$ by \cref{prop:inequality}. Since $s_{(a,b)}(\theta_{[3]})$ is homogeneous of degree $N$, if it were in $\Eplus{N}$, then, since $\cE_N$ is graded, it would be a nonnegative combination of monomials of degree $N$, and $\psi(\delta(s_{(a,b)}(\theta_{[3]})))$ would be nonnegative. It remains to show that $\psi(\delta(s_{(a,b)}(\theta_{[3]})))=-1$.

  By~\eqref{eq:JT}, $s_{(a,b)}(\theta_{[3]})=h_a(\theta_{[3]})\,h_b(\theta_{[3]})-h_{a+1}(\theta_{[3]})\,h_{b-1}(\theta_{[3]})$. By \cref{lem:evaluation}, with $U=[8]\setminus\{6,8\}$, $\psi(\delta(s_{(a,b)}(\theta_{[3]})))$ equals
  \[
    [x^\mu]\Big(h_{a-3}(x_U)h_{b-5}(x_{[8]})+h_{a-5}(x_{[8]})h_{b-3}(x_U)
      -h_{a-2}(x_U)h_{b-6}(x_{[8]})-h_{a-4}(x_{[8]})h_{b-4}(x_U)\Big).
  \]
  Since $6\notin U$, in each term only the factor in $x_{[8]}$ involves $x_6$, so this factor must supply $x_6^{a-4}$. In the first three terms, this factor has degree $b-5$, $a-5$ and $b-6$, respectively, and these are smaller than $a-4$. Hence these terms contribute zero. In the fourth term, $h_{a-4}(x_{[8]})$ must contribute $x_6^{a-4}$, with coefficient one, and then $h_{b-4}(x_U)$ must contribute $x_1^{b-4}$, again with coefficient one since $1\in U$. Therefore $\psi(\delta(s_{(a,b)}(\theta_{[3]})))=-1$.
\end{proof}

\begin{proof}[Proof of \cref{cor:sharp}]
  If $n\ge a+k+1$, then $s_{(a,4)}(\theta_1,\dots,\theta_k)\notin\Ep$ by \cref{thm:family} with $b=4$. If $n\le a+k$, then $h_{a+1}(\theta_1,\dots,\theta_k)=0$ by \cref{cor:pieri}. Hence, by~\eqref{eq:JT},
  \[
    s_{(a,4)}(\theta_1,\dots,\theta_k)=h_4(\theta_1,\dots,\theta_k)\,h_a(\theta_1,\dots,\theta_k),
  \]
  and this lies in $\Ep$ by \cref{cor:pieri}.
\end{proof}

\begin{rmk}\label{rmk:small}
  The second part of the proof of \cref{cor:sharp} shows that $s_{(a,b)}(\theta_1,\dots,\theta_k)\in\Ep$ for all $a\ge b\ge1$ whenever $n\le a+k$. The hypothesis $k\ge3$ in \cref{thm:family} cannot be dropped. For $k=2$, we have $s_{(a,b)}(\theta_1,\theta_2)=e_2(\theta_1,\theta_2)^b\,h_{a-b}(\theta_1,\theta_2)$, which lies in $\Ep$ by \cref{thm:pieri,cor:pieri}, and for $k=1$, the element is zero.
\end{rmk}

\subsection{Conjugate partitions}\label{sec:conjugate}

Following~\cite[Section~11.1]{FK99}, let $\omega\colon\cE_n\to\cE_n$ be the algebra automorphism with $\omega([ij])=[n{+}1{-}j,\,n{+}1{-}i]$ for all distinct $i,j$. It sends each generator $[ij]$ with $i<j$ to a generator of the same form, so it permutes the monomials. Fomin and Kirillov show that $\omega(\theta_i)=-\theta_{n+1-i}$ and $\omega(\fS_w(\theta))=\fS_{w_0ww_0}(\theta)$ for $w\in S_n$~\cite[Equations~(11.2) and (11.3)]{FK99}. If $w$ is Grassmannian with descent at $k$ and shape $\lambda$, then $w_0ww_0$ is Grassmannian with descent at $n-k$ and shape $\lambda'$, the conjugate partition. This gives the following.

\begin{lem}\label{lem:symmetry}
  The map $\omega$ satisfies $\omega^2=\mathrm{id}$ and $\omega(\Ep)=\Ep$. Let $1\le k<n$, and let $\lambda$ be a partition that fits in the $k\times(n-k)$ rectangle. Then $\omega(s_\lambda(\theta_1,\dots,\theta_k))=s_{\lambda'}(\theta_1,\dots,\theta_{n-k})$.
\end{lem}

\begin{cor}\label{cor:conjugate}
  Let $1\le k<n$, and let $\lambda$ be a partition that fits in the $k\times(n-k)$ rectangle. Then $s_\lambda(\theta_1,\dots,\theta_k)\in\Ep$ if and only if $s_{\lambda'}(\theta_1,\dots,\theta_{n-k})\in\Ep$. In particular, the following hold.
  \begin{enumerate}[label=(\alph*)]
    \item If $a\ge b\ge4$, $k\ge a+b-3$ and $n\ge k+3$, then $s_{(2^b,1^{a-b})}(\theta_1,\dots,\theta_k)\notin\Ep$.
    \item If $a\ge4$ and $n\ge k+3$, then $s_{(2^4,1^{a-4})}(\theta_1,\dots,\theta_k)\in\Ep$ if and only if $k\le a$.
  \end{enumerate}
\end{cor}

\begin{proof}
  The first assertion follows from \cref{lem:symmetry}. We put $b=4$ in~(b). In~(a), and in~(b) when $k\ge a$, the partition $(2^b,1^{a-b})$ fits in the $k\times(n-k)$ rectangle. Part~(a) then follows from \cref{thm:family} and part~(b) from \cref{cor:sharp}, applied with $n-k$ in place of $k$, since $(a,b)'=(2^b,1^{a-b})$. If $k<a$ in~(b), then $(2^4,1^{a-4})$ has more than $k$ parts, so $s_{(2^4,1^{a-4})}(\theta_1,\dots,\theta_k)=0$.
\end{proof}

Under the hypotheses of \cref{cor:conjugate}(a), each case is the element $\fS_w(\theta)$ for a Grassmannian permutation $w$ with descent at $k$, and thus a counterexample to \cref{conj:FK}.

\section{The Nichols--Woronowicz algebra}\label{sec:nichols}

The Nichols--Woronowicz algebra $\mathcal B_n$ of~\cite{MS00,Baz06} is a quotient of $\cE_n$. The quotient map is an isomorphism for $n\le5$~\cite[Section~7.2]{Baz06}, and it is not injective for $n\ge6$~\cite[Theorem~1.2]{Zha26}. In this section, we show that the action~\eqref{eq:action} factors through $\mathcal B_n$, and that \cref{thm:main,thm:family} and \cref{cor:sharp,cor:conjugate} hold in $\mathcal B_n$. For $n=8$, we do not know whether the kernel of the quotient map contains a nonzero element of degree eight. If it does not, then the last assertion of \cref{thm:nichols} is equivalent to \cref{thm:main}.

Following~\cite{Baz06}, we recall the construction of $\mathcal B_n$. Let $\mathcal F_n$ be the free associative algebra on the symbols $[ij]$ with $i<j$, and let $\mathcal F_n^d$ be the span of its words of degree $d$. As before, $[ji]$ stands for $-[ij]$, and a permutation $v$ acts on letters by $v([ij])=[v(i)\,v(j)]$. For $1\le r<d$, let $\Psi_r$ be the linear operator on $\mathcal F_n^d$ that replaces the letters $x$ and $y$ in positions $r$ and $r+1$ of a word, where $x=[ij]$, by $t_{ij}(y)$ and $x$. These operators satisfy the braid relations, since they come from the braiding of a Yetter--Drinfeld module. Hence, for $w\in S_d$, the operator $\Psi_w$ obtained from a reduced word of $w$ by replacing each $s_r$ with $\Psi_r$ does not depend on the reduced word. Put $\Sigma_d=\sum_{w\in S_d}\Psi_w$ and $\mathcal I_n=\bigoplus_{d\ge0}\ker\Sigma_d$. Then $\mathcal I_n$ is a two-sided ideal and contains the defining ideal of $\cE_n$. The Nichols--Woronowicz algebra is $\mathcal B_n=\mathcal F_n/\mathcal I_n$. Since $\Sigma_0$ and $\Sigma_1$ are identity maps, $\mathcal I_n$ has no nonzero element of degree at most one.

For $a\ne b$, let $\varepsilon_{ab}$ be the linear form on $\mathcal F_n^1$ with $\varepsilon_{ab}([ab])=1$ and $\varepsilon_{ab}([ij])=0$ for $\{i,j\}\ne\{a,b\}$. For a word $m=x_1\cdots x_d$, put
\[
  D_{ab}(m)=\sum_{r=1}^d\varepsilon_{ab}\big(\pi(x_1\cdots x_{r-1})(x_r)\big)\,x_1\cdots x_{r-1}x_{r+1}\cdots x_d.
\]
The following properties of $\mathcal I_n$ and of the braided partial derivatives $D_{ab}$ are standard for Nichols algebras, and we include short proofs.

\begin{lem}\label{lem:ideal}
  \begin{enumerate}[label=(\alph*)]
    \item For all $a\ne b$, we have $D_{ab}(\mathcal I_n)\subseteq\mathcal I_n$.
    \item For $v\in S_n$ and $z=\sum_m c_m m\in\mathcal I_n$, where $m$ runs over the words, we have $\sum_{\pi(m)=v}c_m m\in\mathcal I_n$.
    \item The maps $\res_S$ and $\omega$, defined on words by the same rules on letters, map $\mathcal I_n$ into $\mathcal I_{n'}$ and into $\mathcal I_n$, respectively.
  \end{enumerate}
\end{lem}

\begin{proof}
  For a word $m=x_1\cdots x_d$, the word $\Psi_1\Psi_2\cdots\Psi_{r-1}(m)$ is the letter $\pi(x_1\cdots x_{r-1})(x_r)$ followed by $x_1\cdots x_{r-1}x_{r+1}\cdots x_d$. Hence $D_{ab}=(\varepsilon_{ab}\otimes\mathrm{id})\circ\Theta_d$ on $\mathcal F_n^d$, where $\Theta_d=\sum_{r=1}^d\Psi_1\cdots\Psi_{r-1}$ and $\varepsilon_{ab}\otimes\mathrm{id}$ applies $\varepsilon_{ab}$ to the first letter of a word. Every $w\in S_d$ can be written uniquely as $w=w'\,s_1s_2\cdots s_{r-1}$ with $w'(1)=1$ and $1\le r\le d$, and a reduced word of $w'$ followed by $s_1s_2\cdots s_{r-1}$ is a reduced word of $w$. Hence $\Psi_w=\Psi_{w'}\Psi_1\cdots\Psi_{r-1}$, and $\Sigma_d=(\mathrm{id}\otimes\Sigma_{d-1})\circ\Theta_d$, where $\mathrm{id}\otimes\Sigma_{d-1}$ acts on the last $d-1$ letters, and therefore $\Sigma_{d-1}\circ D_{ab}=(\varepsilon_{ab}\otimes\mathrm{id})\circ\Sigma_d$. This gives~(a). The operators $\Psi_r$ preserve $\pi$, because $t_{t_{ij}(k)\,t_{ij}(l)}\,t_{ij}=t_{ij}\,t_{kl}$. Hence so does $\Sigma_d$, which gives~(b). Finally, let $f$ be $\res_S$ or $\omega$. For letters $x=[ij]$ and $y$, we have $f(t_{ij}(y))\,f(x)=\Psi_1(f(x)f(y))$. For $\res_S$, this holds because $t_{ij}$ preserves $S$ when $i,j\in S$, and both sides vanish otherwise. For $\omega$, it holds because $\omega(x)=-w_0(x)$ and the two signs cancel. Since $f$ is multiplicative on words, it commutes with every $\Psi_r$, hence with $\Sigma_d$, which gives~(c).
\end{proof}

Words act on $\QQ[S_n]$ by~\eqref{eq:action}, so $\QQ[S_n]$ is a right $\mathcal F_n$-module.

\begin{lem}\label{lem:commute}
  Let $u\in S_n$ and $1\le r<n$, and put $a=u^{-1}(r)$ and $b=u^{-1}(r+1)$. For every $z\in\mathcal F_n$,
  \[
    (s_ru)\cdot z=s_r\,(u\cdot z)-u\cdot D_{ab}(z),
  \]
  where $s_r$ acts on $\QQ[S_n]$ by left multiplication.
\end{lem}

\begin{proof}
  Both sides are linear in $z$, so we may assume that $z$ is a word $m$. We use induction on the degree of $m$. For the empty word, both sides are $s_ru$. Let $m=xm'$ with a letter $x=[ij]$, $i<j$. The permutation $s_ru$ is $u$ with the values $r$ and $r+1$ exchanged, and these values are in positions $a$ and $b$. Hence $u(i)<u(j)$ and $s_ru(i)<s_ru(j)$ are equivalent unless $\{i,j\}=\{a,b\}$. In that case, the first holds if and only if $a<b$, and the second if and only if $b<a$. Since $s_ru\,t_{ab}=u$, in all cases
  \[
    (s_ru)\cdot x=s_r\,(u\cdot x)-\varepsilon_{ab}(x)\,u.
  \]
  Put $v=u\cdot x$. If $v\ne0$, then $v=ut_{ij}$, so $v^{-1}(r)=t_{ij}(a)$ and $v^{-1}(r+1)=t_{ij}(b)$, and by induction $(s_rv)\cdot m'=s_r\,(v\cdot m')-v\cdot D_{t_{ij}(a)\,t_{ij}(b)}(m')$. This also holds for $v=0$. Therefore
  \[
    (s_ru)\cdot m=(s_rv)\cdot m'-\varepsilon_{ab}(x)\,u\cdot m'
    =s_r\,(u\cdot m)-u\cdot\big(x\,D_{t_{ij}(a)\,t_{ij}(b)}(m')+\varepsilon_{ab}(x)\,m'\big),
  \]
  and the last bracket is $D_{ab}(m)$, because $\varepsilon_{ab}(t_{ij}(y))=\varepsilon_{t_{ij}(a)\,t_{ij}(b)}(y)$ for every letter $y$.
\end{proof}

\Cref{lem:commute} is analogous to~\cite[Equation~(9)]{Lee18}. In that paper, a generator $x_r$ corresponding to $s_r$ satisfies $x_rz=s_r(z)\,x_r+\Delta_{r,r+1}(z)$ for every $z\in\cE_n$. In this identity, the operator $\Delta_{r,r+1}$ of~\cite[Equation~(9.1)]{FK99} plays the role of $D_{ab}$, and \cite[Lemma~7.2]{Lee18} obtains the extended Bruhat action from the relations satisfied by the generators $x_r$.

\begin{prop}\label{prop:nichols}
  Every $z\in\mathcal I_n$ satisfies $u\cdot z=0$ for all $u\in S_n$. Hence the action~\eqref{eq:action} of $\cE_n$ on $\QQ[S_n]$ factors through $\mathcal B_n$.
\end{prop}

\begin{proof}
  We may assume that $z\in\ker\Sigma_d$ with $d\ge2$, and we use induction on $d$. By \cref{lem:ideal}(a), $D_{ab}(z)\in\ker\Sigma_{d-1}$ for all $a\ne b$. This element is zero if $d=2$, and it acts by zero by induction if $d\ge3$. By \cref{lem:commute}, $(s_ru)\cdot z=s_r\,(u\cdot z)$ for all $u\in S_n$ and $1\le r<n$, hence $(wu)\cdot z=w\,(u\cdot z)$ for all $w\in S_n$. Since $w_0\cdot[ij]=0$ for all $i<j$, we have $w_0\cdot z=0$, and therefore $(ww_0)\cdot z=0$ for every $w\in S_n$.
\end{proof}

Let $\mathcal B_n^{+}$ be the set of nonnegative rational combinations of images of monomials in $\mathcal B_n$.

\begin{thm}\label{thm:nichols}
  \Cref{thm:main,thm:family}, \cref{cor:sharp} and \cref{cor:conjugate} remain true when $\cE_n$ is replaced by $\mathcal B_n$ and $\Ep$ by $\mathcal B_n^{+}$. In particular, the image of $\fS_{16723458}(\theta)$ in $\mathcal B_8$ does not lie in $\mathcal B_8^{+}$.
\end{thm}

\begin{proof}
  The quotient map sends $\Ep$ into $\mathcal B_n^{+}$, and, by \cref{lem:ideal}(c), the map $\omega$ induces a map on $\mathcal B_n$ that permutes the images of monomials. So it suffices to consider \cref{thm:main,thm:family}. Their proofs give a linear form on $\cE_n$ that is nonnegative on monomials of degree $d$ and negative on a homogeneous element of degree $d$. The form is $\psi$ in the first proof and $\psi\circ\delta\circ\res_S$ in the second. Since $\mathcal I_n$ is homogeneous, $\mathcal B_n$ is graded. Hence, if the image of a homogeneous element of degree $d$ lies in $\mathcal B_n^{+}$, then it is a nonnegative rational combination of images of monomials of degree $d$. It therefore suffices to show that the pullbacks of these forms to $\mathcal F_n$ vanish on $\mathcal I_n$. By \cref{prop:nichols}, $\psi$ vanishes on $\mathcal I_8$, and $\res_S$ maps $\mathcal I_n$ into $\mathcal I_N$ by \cref{lem:ideal}(c). We also write $\delta_{\ell,q}$ for the linear map $\mathcal F_\ell\to\mathcal F_{\ell-1}$ given on words by the same rule. It remains to show that $\delta_{\ell,q}(\mathcal I_\ell)\subseteq\mathcal I_{\ell-1}$ for $9\le\ell\le N$ and $q\in[\ell-1]$. We claim that, for every word $m$ of $\mathcal F_\ell$,
  \[
    \delta_{\ell,q}(m)=
    \begin{cases}
      \res_{[\ell-1]}\Big(\sum_{j=1}^{\ell-1}D_{j\ell}(m)\Big) & \text{if }\pi(m)(q)=\ell,\\
      0 & \text{otherwise.}
    \end{cases}
  \]
  Each term of $D_{j\ell}(m)$ is $m$ with one letter deleted, with a coefficient. Suppose that the coefficient is nonzero and that $\res_{[\ell-1]}$ does not map the term to zero. Then no remaining letter involves $\ell$, so the letters before the deleted one fix $\ell$, and the deleted letter involves $\ell$. Hence $\ell$ occurs in exactly one letter of $m$, so $m=m'[i\ell]m''$, and the term is $m'm''$ with coefficient $\varepsilon_{j\ell}([\pi(m')(i)\,\ell])$, which is $1$ for $j=\pi(m')(i)$ and $0$ for the other $j$. Conversely, if $\ell$ occurs in exactly one letter of $m$, deleting any other letter leaves a word that $\res_{[\ell-1]}$ maps to zero. Moreover, $\pi(m)(q)=\pi(m')\,t_{i\ell}\,\pi(m'')(q)$, and $\pi(m')$ and $\pi(m'')$ fix $\ell$, so $\pi(m)(q)=\ell$ if and only if $\pi(m'')(q)=i$. This proves the claim. For $z=\sum_m c_m m\in\mathcal I_\ell$, the element $\sum_{\pi(m)(q)=\ell}c_m m$ lies in $\mathcal I_\ell$ by \cref{lem:ideal}(b), so the claim and \cref{lem:ideal}(a) and~(c) give $\delta_{\ell,q}(z)\in\mathcal I_{\ell-1}$.
\end{proof}

\section{Implications for related conjectures}\label{sec:implications}

In this section, we show that several conjectures related to \cref{conj:FK} fail, and we compare \cref{thm:main} with the conjecture of Fan, Guo and Xiong. The proofs of the corollaries below are straightforward, and we omit them except for \cref{cor:real}. Throughout the section, $n\ge8$ and $w\in S_n$ is the Grassmannian permutation with descent at $3$ and shape $(4,4)$, so that $w(1),\dots,w(8)$ are $1,6,7,2,3,4,5,8$ and $w(j)=j$ for $j>8$. Then $\fS_w(\theta)=s_{(4,4)}(\theta_1,\theta_2,\theta_3)$, which does not lie in $\Ep$ by \cref{thm:family}.

M\'esz\'aros, Panova and Postnikov~\cite[Conjecture~1]{MPP14} stated \cref{conj:FK} for the algebra $\cE_n$ over $\mathbb C$, with nonnegative coefficients.

\begin{cor}\label{cor:real}
  The element $\fS_w(\theta)$ is not a nonnegative real combination of monomials in $\cE_n\otimes_\QQ\mathbb C$. In particular, \cite[Conjecture~1]{MPP14} fails for $w$.
\end{cor}

\begin{proof}
  The map $\res_{[8]}$ sends each generator to a generator or to zero, so it maps each monomial of degree eight to a monomial of degree eight or to zero. By \cref{lem:restriction}, it maps $\fS_w(\theta)$ to $s_{(4,4)}(\theta_1,\theta_2,\theta_3)\in\cE_8$. Hence, by Propositions~\labelcref{prop:inequality} and~\labelcref{prop:coefficients}, the $\mathbb C$-linear extension of $\psi\circ\res_{[8]}$ to $\cE_n\otimes_\QQ\mathbb C$ is nonnegative on monomials of degree eight and takes the value $-1$ on $\fS_w(\theta)$. Since $\fS_w(\theta)$ is homogeneous of degree eight, the claim follows as in the proof of \cref{thm:main}.
\end{proof}

In~\cite[Conjecture~8.5]{FK99}, Fomin and Kirillov conjectured that the elements $\fS_u(\theta)$ with $u\in S_n$ are the additive generators of the intersection of the set of nonnegative integer combinations of monomials with the subalgebra of $\cE_n$ generated by $\theta_1,\dots,\theta_n$. This conjecture is restated in~\cite[Conjecture~12]{Fom99}.

\begin{cor}\label{cor:cone}
  The element $\fS_w(\theta)$ does not lie in the intersection of $\Ep$ with the subalgebra of $\cE_n$ generated by $\theta_1,\dots,\theta_n$. In particular, \cite[Conjecture~8.5]{FK99} fails for $\cE_n$.
\end{cor}

Fomin and Kirillov~\cite[Definition~12.1]{FK99} defined the quantum deformation $\cE_n^q$ of $\cE_n$ as the algebra over $\ZZ[q_1,\dots,q_{n-1}]$ with generators $[ij]$, $i<j$, and the same relations as $\cE_n$, except that $[i,i+1]^2=q_i$ for $1\le i<n$. Its Dunkl elements $\theta_1,\dots,\theta_n$ are given by the same formula as in $\cE_n$. The strong nonnegativity conjecture~\cite[Conjecture~14.1]{FK99}, restated in~\cite[Conjecture~16]{Fom99}, says that, for every $u\in S_n$, the element $\fS_u^q(\theta_1,\dots,\theta_n)$ of $\cE_n^q$ is a nonnegative integer combination of monomials, where $\fS_u^q$ is the quantum Schubert polynomial of~\cite{FGP97}. M\'esz\'aros, Panova and Postnikov~\cite[Conjecture~4]{MPP14} stated it over $\mathbb C$, with nonnegative coefficients. Setting $q_1=\dots=q_{n-1}=0$ gives a surjection from $\cE_n^q$ onto $\cE_n$ over $\ZZ$ that maps each generator $[ij]$ to $[ij]$. It maps $\fS_u^q(\theta_1,\dots,\theta_n)$ to $\fS_u(\theta)$, because $\fS_u^q$ becomes $\fS_u$ when $q_1=\dots=q_{n-1}=0$~\cite[Property~2]{Fom99}.

\begin{cor}\label{cor:quantum}
  The element $\fS_w^q(\theta_1,\dots,\theta_n)$ is not a nonnegative real combination of monomials in $\cE_n^q\otimes_\ZZ\mathbb C$. In particular, \cite[Conjecture~14.1]{FK99} and \cite[Conjecture~4]{MPP14} fail for $w$.
\end{cor}

In~\cite{Len05}, Lenart defined $K$-theoretic Dunkl elements $\kappa_1,\dots,\kappa_n$ in $\cE_n$, following a suggestion of Yong. Each $\kappa_i$ is a polynomial in the generators with zero constant term, and its component of degree one is $\theta_i$. For $u\in S_n$, the component of lowest degree of the Grothendieck polynomial $\mathfrak G_u$ of Lascoux and Sch\"utzenberger is $\fS_u$, so the component of degree $\ell(u)$ of $\mathfrak G_u(\kappa_1,\dots,\kappa_n)$ is $\fS_u(\theta)$, where $\ell(u)$ is the number of inversions of $u$. The $K$-theoretic nonnegativity conjecture of Yong, stated in~\cite[Conjecture~3.2]{Len05}, says that, for every $u\in S_n$ and $d\ge0$, the component of degree $d$ of $(-1)^{d-\ell(u)}\mathfrak G_u(\kappa_1,\dots,\kappa_n)$ is a nonnegative combination of monomials.

\begin{cor}\label{cor:Ktheory}
  The component of degree eight of $\mathfrak G_w(\kappa_1,\dots,\kappa_n)$ does not lie in $\Ep$. In particular, \cite[Conjecture~3.2]{Len05} fails for $w$.
\end{cor}

Kirillov~\cite{Kir16} studied the algebras $3T_n(\beta)$, and his nil-quotient algebra $3T_n^{(0)}$ is $\cE_n$ over $\ZZ$, with generators $u_{ij}$ corresponding to $[ij]$. He conjectured~\cite[Conjecture~5.87]{Kir16} that, for every partition $\lambda$ and every $m$, the element $s_\lambda(\theta_1,\dots,\theta_m)$ of $3T_n^{(0)}$ is a sum of monomials with coefficient one, whose number is given by an explicit product formula.

\begin{cor}\label{cor:Kirillov}
  Let $a\ge b\ge4$. Then~\cite[Conjecture~5.87]{Kir16} fails for $\lambda=(a,b)$ when $m\ge3$ and $n\ge a+b+m-3$, and for $\lambda=(2^b,1^{a-b})$ when $m\ge a+b-3$ and $n\ge m+3$.
\end{cor}

In~\cite{Lee19aff}, Lee introduced an affine analogue of $\cE_n$ for the affine flag variety of $\mathrm{SL}_n$, which is of affine type A. Assuming~\cite[Conjecture~8.1]{Lee19aff}, he defined affine Schubert elements in this algebra, and he conjectured that they are nonnegative combinations of monomials~\cite[Conjecture~8.2]{Lee19aff}. He states that this conjecture implies \cref{conj:FK}~\cite[Section~8]{Lee19aff}.

\begin{cor}\label{cor:Lee}
  If Conjectures~8.1 and~8.2 of~\cite{Lee19aff} together imply \cref{conj:FK}, then they do not both hold.
\end{cor}

Finally, we compare \cref{thm:main} with the conjecture of Fan, Guo and Xiong. By~\cite{FGX26}, for $u,v,y\in S_n$, the coefficient $\ip{u\cdot\fS_y(\theta)}{v}$ is the coefficient of the Chern--Schwartz--Mac\-Pherson class of the opposite Schubert cell of $v$ in the product of the Chern--Schwartz--Mac\-Pherson class of the opposite Schubert cell of $u$ with the opposite Schubert class of $y$. In type A, their conjecture~\cite[Conjecture~9.1]{FGX26} says that these coefficients are nonnegative, and they have checked it for $n\le8$. For $n=8$ and $y=w$, a computer calculation shows that $1{,}065{,}600$ of these coefficients are nonzero and that each of them lies between $1$ and $5$. Thus these coefficients satisfy their conjecture and the equivalent conjecture of Kumar~\cite[Conjecture~B]{Kum24}. The obstruction in \cref{thm:main} comes from $\psi$, a signed sum of five of these coefficients, and not from any one of them.

\appendix
\crefalias{section}{appendix}

\section{Partitions with second part at most three}\label{app:three}

In this appendix, we prove the following theorem and deduce that \cref{conj:FK} holds for every Grassmannian permutation in $S_n$ with $n\le7$.

\begin{thm}\label{thm:three}
  Let $a\ge b\ge1$ with $b\le3$, and let $1\le k<n$. Then $s_{(a,b)}(\theta_1,\dots,\theta_k)$ is a nonnegative integer linear combination of monomials.
\end{thm}

For $b\le2$, this is a case of~\cite[Theorem~2]{MPP14}. By \cref{cor:sharp}, the bound $b\le3$ cannot be replaced by $b\le4$. In this appendix, we call an element of $\cE_n$ \emph{positive} if it is a nonnegative integer linear combination of monomials. Sums and products of positive elements are positive. The arguments of this appendix are valid for $\cE_n$ over $\ZZ$, so \cref{thm:three,cor:small} also hold there.

For a word $m$, let $\Gamma(m)$ be the graph with vertex set $[n]$ and an edge joining $i$ and $j$ for each letter $[ij]$ of $m$. Let $\Pi(m)$ be the set partition of $[n]$ into the vertex sets of the connected components of $\Gamma(m)$. Blasiak, Liu and M\'esz\'aros~\cite{BLM16} observed that the defining relations of $\cE_n$ are homogeneous with respect to $\Pi$, so $\cE_n$ is graded by the set partitions of $[n]$. For a set partition $\rho$, let $\operatorname{pr}_\rho\colon\cE_n\to\cE_n$ be the projection onto the component of $\rho$. It maps positive elements to positive elements, and an element $z$ is positive if $\operatorname{pr}_\rho(z)$ is positive for every $\rho$. A word $m$ is \emph{connected} if $\Gamma(m)$ is connected, and the \emph{connected part} of $z\in\cE_n$ is $\operatorname{pr}_{\{[n]\}}(z)$. The set of indices occurring in $m$ is the union of the parts of $\Pi(m)$ with at least two elements, so $\cE_n$ is also graded by this set.

Fix $1\le k<n$, write $h_r=h_r(\theta_1,\dots,\theta_k)$ for $r\in\ZZ$, and put $\cH_{k,n}(r)=\varnothing$ for $r<0$. By \cref{cor:pieri}, $h_rh_s$ is the sum of $m_1m_2$ over all pairs $(m_1,m_2)\in\cH_{k,n}(r)\times\cH_{k,n}(s)$. In such a pair, a high index occurs at most once in $m_1$ and at most once in $m_2$, so it occurs at most twice in $m_1m_2$. A set $U$ of high indices is \emph{closed} for the pair if, for every low index $i$, the letters $[ic]$ with $c\in U$ form a final segment of the block of $i$ in $m_1$ and an initial segment of the block of $i$ in $m_2$. Intersections of closed sets are closed, so every set of high indices is contained in a smallest closed set, its \emph{closure}.

Let $V$ be closed for $(m_1,m_2)$. Let $m_1'$ and $m_2'$ be the subwords of $m_1$ and $m_2$ formed by the letters $[ic]$ with $c\in V$, and let $m_1''$ and $m_2''$ be formed by the other letters. These four words lie in the sets $\cH_{k,n}(\cdot)$, and
\begin{equation}\label{eq:split}
  m_1=m_1''m_1',\qquad m_2=m_2'm_2''
\end{equation}
in $\cE_n$, since letters with different low indices and different high indices commute. Since $V$ is closed, a subset of $V$ is closed for $(m_1',m_2')$ if and only if it is closed for $(m_1,m_2)$. Conversely, let $m_1'$ and $m_2'$ be words in the sets $\cH_{k,n}(\cdot)$ with all high indices in $V$, and let $m_1''$ and $m_2''$ be such words with no high index in $V$. Sorting the letters of $m_1''m_1'$ and of $m_2'm_2''$ by low index, without changing the order of letters with the same low index, gives the only pair $(m_1,m_2)$ for which $V$ is closed and which yields these four words.

For a set $U$ of high indices and $r,s\in\ZZ$, let $f_U(r,s)$ be the sum of $m_1m_2$ over the pairs $(m_1,m_2)\in\cH_{k,n}(r)\times\cH_{k,n}(s)$ such that $U$ is the set of high indices occurring in $m_1m_2$ and $U$ is the closure of the set of high indices occurring once in $m_1m_2$.

\begin{lem}\label{lem:swap}
  For every set $U$ of high indices and all $r,s\in\ZZ$, we have $f_U(r,s)=f_U(s,r)$ in $\cE_n$.
\end{lem}

\begin{proof}
  We use induction on $|U|$. Let $g_U(r,s)$ be the sum of $m_1m_2$ over all pairs in $\cH_{k,n}(r)\times\cH_{k,n}(s)$ in which the set of high indices occurring is $U$. Since the Dunkl elements commute, $h_rh_s=h_sh_r$, and projecting this identity onto the span of the words whose set of occurring high indices is $U$ gives $g_U(r,s)=g_U(s,r)$.

  For a pair counted in $g_U(r,s)$, let $V$ be the closure of the set of high indices occurring once. Then $V\subseteq U$, and every index in $U\setminus V$ occurs twice. Put $d=|U\setminus V|$. By~\eqref{eq:split}, we have $m_1m_2=m_1''(m_1'm_2')m_2''$ in $\cE_n$, where $(m_1',m_2')$ is a pair counted in $f_V(r-d,s-d)$, and $m_1''$ and $m_2''$ are words in $\cH_{k,n}(d)$ whose set of high indices is $U\setminus V$. Conversely, each choice of $V\subseteq U$, of such a pair $(m_1',m_2')$ and of such words $m_1''$ and $m_2''$ arises from exactly one pair counted in $g_U(r,s)$. Hence
  \[
    g_U(r,s)=\sum_{V\subseteq U}\ \sum_{m_1'',m_2''}m_1''\,f_V\big(r-|U\setminus V|,\,s-|U\setminus V|\big)\,m_2'',
  \]
  where $m_1''$ and $m_2''$ run over the words in $\cH_{k,n}(|U\setminus V|)$ whose set of high indices is $U\setminus V$. By induction, the terms with $V\ne U$ do not change when $r$ and $s$ are exchanged, and neither does $g_U(r,s)$. Hence the term with $V=U$, which is $f_U(r,s)$, does not change either.
\end{proof}

\begin{lem}\label{lem:tree}
  Let $n\ge2k+1$ and $a=n-k-1$. Then the connected part of $s_{(a,k)}(\theta_1,\dots,\theta_k)$ is positive.
\end{lem}

\begin{proof}
  By~\eqref{eq:JT}, $s_{(a,k)}(\theta_1,\dots,\theta_k)=h_kh_a-h_{k-1}h_{a+1}$. A connected word involves every index. Let $z$ be the projection of $h_kh_a-h_{k-1}h_{a+1}$ onto the span of the words in which every high index occurs. Then $s_{(a,k)}(\theta_1,\dots,\theta_k)$ and $z$ have the same connected part.

  We say that a pair $(m_1,m_2)$ in which all $n-k$ high indices occur is of the \emph{first kind} if it lies in $\cH_{k,n}(k)\times\cH_{k,n}(a)$ and of the \emph{second kind} if it lies in $\cH_{k,n}(k-1)\times\cH_{k,n}(a+1)$. For such a pair, $m_1m_2$ has degree $n-1$, so exactly $k-1$ high indices occur twice, and $n-2k+1\ge1$ occur once. For a pair of the second kind, $m_2$ contains all high indices, so no high index of $m_1$ occurs once. For a pair of the first kind, it follows that exactly one high index of $m_1$ occurs once. We call a high index $c$ \emph{free} for the pair if $c$ occurs once and the closure of $\{c\}$ contains no other high index that occurs once. We claim that
  \begin{equation}\label{eq:free}
    z=\sum_{(m_1,m_2)}\big(1-\epsilon(m_1,m_2)\big)\,m_1m_2+\sum_{(m_1,m_2)}\big(e(m_1,m_2)-1\big)\,m_1m_2,
  \end{equation}
  where the first sum runs over the pairs of the first kind and the second over the pairs of the second kind. Here $\epsilon(m_1,m_2)$ is $1$ if the high index of $m_1$ that occurs once is free and $0$ otherwise, and $e(m_1,m_2)$ is the number of free high indices.

  The element $z$ is the sum of $m_1m_2$ over the pairs of the first kind minus the sum over the pairs of the second kind. Thus \eqref{eq:free} says that the sum of $e(m_1,m_2)\,m_1m_2$ over the pairs of the second kind equals the sum of $\epsilon(m_1,m_2)\,m_1m_2$ over the pairs of the first kind. Let $U$ be a nonempty set of high indices, let $U^c$ be its complement in $\{k+1,\dots,n\}$, let $m_1''\in\cH_{k,n}(k-|U|)$ be a word with all high indices in $U^c$, and let $m_2''\in\cH_{k,n}(n-k-|U|)$ be a word whose set of high indices is $U^c$. By \cref{lem:swap},
  \[
    m_1''\,f_U(|U|-1,|U|)\,m_2''=m_1''\,f_U(|U|,|U|-1)\,m_2''.
  \]
  We sum this over all choices of $U$, $m_1''$ and $m_2''$. A pair $(m_1',m_2')$ counted in $f_U(|U|-1,|U|)$ has exactly one high index $c$ that occurs once, this index lies in $m_2'$, and $U$ is the closure of $\{c\}$. By~\eqref{eq:split} and the facts that follow it, the products $m_1''m_1'm_2'm_2''$ on the left are, in $\cE_n$, the products $m_1m_2$ over the pairs of the second kind. Each of them is taken once for each free high index $c$, with $U$ the closure of $\{c\}$. In the same way, the products on the right are the products $m_1m_2$ over the pairs of the first kind for which the high index of $m_1$ occurring once is free, each taken once. This proves~\eqref{eq:free}.

  By~\eqref{eq:free}, the connected part of $s_{(a,k)}(\theta_1,\dots,\theta_k)$ is the sum of the terms on the right-hand side of~\eqref{eq:free} with $m_1m_2$ connected. It remains to show that $e(m_1,m_2)\ge1$ for every pair $(m_1,m_2)$ of the second kind with $m_1m_2$ connected. For such a pair, $\Gamma(m_1m_2)$ is a tree, since it is connected and has $n$ vertices and $n-1$ edges. For distinct high indices $c$ and $c'$, write $c\to c'$ if, for some low index $i$, the letter $[ic']$ comes after $[ic]$ in the block of $i$ in $m_1$ or before $[ic]$ in the block of $i$ in $m_2$. A set of high indices is closed if and only if it contains $c'$ whenever it contains $c$ and $c\to c'$. Thus the closure of $\{c\}$ consists of $c$ and the indices that can be reached from $c$ along arrows.

  Suppose that there is a cycle $c_1\to c_2\to\cdots\to c_t\to c_{t+1}=c_1$ with $t\ge2$, and choose one with $t$ minimal, so that $c_1,\dots,c_t$ are distinct. Each arrow $c_j\to c_{j+1}$ comes from two letters $[i_jc_j]$ and $[i_jc_{j+1}]$ of one block, the block of a low index $i_j$ in $m_1$ or in $m_2$. If two consecutive arrows $c_j\to c_{j+1}\to c_{j+2}$, with indices modulo $t$, came from the same block, then $[i_jc_{j+2}]$ would come after $[i_jc_j]$ in $m_1$ or before it in $m_2$. This is impossible for $t=2$, where $c_{j+2}=c_j$, and for $t\ge3$, it would give $c_j\to c_{j+2}$ and a shorter cycle. Hence the closed walk $c_1,i_1,c_2,i_2,\dots,c_t,i_t,c_1$ in $\Gamma(m_1m_2)$ that passes from $c_j$ to $c_{j+1}$ along the edges of the two letters giving the arrow $c_j\to c_{j+1}$ never traverses an edge and then the same edge back. A tree has no such walk. Hence there is no cycle of arrows, and reachability along arrows is a partial order on the high indices. Choose a high index $c$ that occurs once such that no other high index occurring once can be reached from $c$. Then $c$ is free, so $e(m_1,m_2)\ge1$.
\end{proof}

\begin{lem}\label{lem:connected}
  Let $a\ge b\ge0$ with $b\le3$, and let $1\le k<n$. Then the connected part of $s_{(a,b)}(\theta_1,\dots,\theta_k)$ is positive.
\end{lem}

\begin{proof}
  If $b=0$, then $s_{(a)}(\theta_1,\dots,\theta_k)=h_a$ is positive by \cref{cor:pieri}. If $a\ge n-k$ or $k\le2$, then $s_{(a,b)}(\theta_1,\dots,\theta_k)$ is positive by the argument of \cref{rmk:small}. Otherwise $k\ge3$, $b\ge1$ and $a\le n-k-1$. A connected word has degree at least $n-1$, so the connected part is zero unless $a+b\ge n-1$, that is, $b\ge n-1-a\ge k$. Since $b\le3\le k$, this leaves only $k=b=3$ and $a=n-4\ge3$, and then \cref{lem:tree} applies.
\end{proof}

\begin{proof}[Proof of \cref{thm:three}]
  Let $y_1$ and $y_2$ be commuting variables that commute with $\cE_n$. Since the Dunkl elements commute, the Cauchy identity gives
  \[
    \sum_{r,s\ge0}h_rh_s\,y_1^ry_2^s=\prod_{i=1}^k\frac{1}{(1-\theta_iy_1)(1-\theta_iy_2)}=\sum_\lambda s_\lambda(\theta_1,\dots,\theta_k)\,s_\lambda(y_1,y_2)
  \]
  in $\cE_n[[y_1,y_2]]$, where $\lambda$ runs over the partitions with at most two parts.

  Let $\rho$ be a set partition of $[n]$, and for $S\in\rho$, let $\rho_S$ be the set partition whose parts are $S$ and the sets $\{i\}$ with $i\notin S$. Let $(m_1,m_2)$ be a pair with $\Pi(m_1m_2)=\rho$. For $S\in\rho$, let $m_1^S$ and $m_2^S$ be the subwords of $m_1$ and $m_2$ formed by the letters with indices in $S$. Since letters with indices in different parts commute, $m_1m_2$ is the product of the elements $m_1^Sm_2^S$, which commute with each other, and $\Pi(m_1^Sm_2^S)=\rho_S$. Conversely, every family of pairs $(m_1^S,m_2^S)$ with $\Pi(m_1^Sm_2^S)=\rho_S$ for $S\in\rho$ arises in this way from exactly one pair. Hence
  \[
    \sum_{r,s\ge0}\operatorname{pr}_\rho(h_rh_s)\,y_1^ry_2^s=\prod_{S\in\rho}\ \sum_{r,s\ge0}\operatorname{pr}_{\rho_S}(h_rh_s)\,y_1^ry_2^s,
  \]
  and by the Cauchy identity,
  \[
    \sum_\lambda\operatorname{pr}_\rho\big(s_\lambda(\theta_1,\dots,\theta_k)\big)\,s_\lambda(y_1,y_2)=\prod_{S\in\rho}\ \sum_\lambda\operatorname{pr}_{\rho_S}\big(s_\lambda(\theta_1,\dots,\theta_k)\big)\,s_\lambda(y_1,y_2).
  \]
  By the Littlewood--Richardson rule, the coefficient of $s_{(a,b)}(y_1,y_2)$ in a product of polynomials $s_{\lambda^S}(y_1,y_2)$ is a nonnegative integer, and it is zero unless every $\lambda^S$ is contained in $(a,b)$. Since the polynomials $s_\lambda(y_1,y_2)$ are linearly independent over $\cE_n$, the element $\operatorname{pr}_\rho(s_{(a,b)}(\theta_1,\dots,\theta_k))$ is a nonnegative integer linear combination of products of elements $\operatorname{pr}_{\rho_S}(s_{\lambda^S}(\theta_1,\dots,\theta_k))$ with $S\in\rho$ and $\lambda^S$ a partition whose second part is at most $b\le3$. It therefore suffices to show that $\operatorname{pr}_{\rho_S}(s_\lambda(\theta_1,\dots,\theta_k))$ is positive for every nonempty subset $S\subseteq[n]$ and every partition $\lambda$ with at most two parts whose second part is at most $3$.

  If $|S|=1$, this element is $1$ for $\lambda=\varnothing$ and zero otherwise. Let $|S|\ge2$, put $n'=|S|$ and $k'=|S\cap[k]|$, let $\iota\colon S\to[n']$ be the increasing bijection, and let $\iota^*\colon\cE_{n'}\to\cE_n$ be the algebra homomorphism with $\iota^*([\iota(i)\iota(i')])=[ii']$ for $i<i'$ in $S$, which is well defined since $\iota^{-1}$ is increasing. If $k'=0$ or $k'=n'$, no letter of a word in $\cH_{k,n}(r)$ has both indices in $S$, so the element is zero. Otherwise $\iota^*$ maps $\cH_{k',n'}(r)$ bijectively onto the set of words in $\cH_{k,n}(r)$ with all indices in $S$, and it maps the connected words of $\cE_{n'}$ onto the words $m$ of $\cE_n$ with $\Pi(m)=\rho_S$. By~\eqref{eq:JT} and \cref{cor:pieri}, applied in $\cE_{n'}$ and in $\cE_n$, the element $\operatorname{pr}_{\rho_S}(s_\lambda(\theta_1,\dots,\theta_k))$ is the image under $\iota^*$ of the connected part of $s_\lambda(\theta_1,\dots,\theta_{k'})\in\cE_{n'}$. This connected part is positive by \cref{lem:connected}, and $\iota^*$ maps monomials to monomials.
\end{proof}

\begin{cor}\label{cor:small}
  Let $n\le7$, and let $w\in S_n$ be a Grassmannian permutation. Then $\fS_w(\theta)$ is a nonnegative integer linear combination of monomials.
\end{cor}

\begin{proof}
  Let $k$ be the descent of $w$ and $\lambda$ its shape, so that $\fS_w(\theta)=s_\lambda(\theta_1,\dots,\theta_k)$ and $\lambda$ fits in the $k\times(n-k)$ rectangle. Since $\omega$ permutes the monomials, \cref{lem:symmetry} lets us replace $k$ and $\lambda$ by $n-k$ and $\lambda'$. Thus we may assume $k\le n-k$, and hence $k\le3$. If $k\le2$, the element is positive by \cref{cor:pieri} and the argument of \cref{rmk:small}. Let $k=3$, and put $a=\lambda_1-\lambda_3$ and $b=\lambda_2-\lambda_3$. In three commuting variables, $s_\lambda=e_3^{\lambda_3}s_{(a,b)}$, and $e_3(\theta_1,\theta_2,\theta_3)$ is positive by \cref{thm:pieri}. If $b=0$, then $s_{(a,b)}=h_a$, and if $1\le b\le3$, then $s_{(a,b)}(\theta_1,\theta_2,\theta_3)$ is positive by \cref{thm:three}. Otherwise $4\le b\le a\le n-3\le4$, so $a=b=4=n-3$, and $s_{(4,4)}(\theta_1,\theta_2,\theta_3)$ is positive by the argument of \cref{rmk:small}.
\end{proof}

\section*{Acknowledgments}

The author was supported by a KIAS Individual Grant (AP098201) via the Center for Artificial Intelligence and Natural Sciences at Korea Institute for Advanced Study.

\section*{Declaration of generative AI and AI-assisted technologies in the manuscript preparation process}

The results of this paper were obtained through extensive discussions between the author and the generative AI tools Claude Opus~5.5 (Anthropic) and GPT-6.2 Astra (OpenAI). During the preparation of this work, the author used Claude Opus~5.5 and GPT-6.3 Astra to write and revise the text. After using these tools, the author reviewed and edited the content as needed and takes full responsibility for the content of the publication.

\bibliographystyle{alpha}
\bibliography{refs}

\end{document}